\documentclass[11pt]{article}
\usepackage[margin=.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ind}{\mathbf 1}
\newcommand{\sg}{\mathfrak S}

\newcommand{\E}{\mathbb E}
\title{The least cap for removing primes below the square-root twisted level}
\author{Wren Aquila}
\date{28 November 2026}
\hypersetup{pdftitle={The least cap for removing primes below the square-root twisted level},pdfauthor={Wren Aquila}}
\begin{document}
\maketitle
\begin{abstract}
Let \(C_*(h)\) be the least uniform bound, in the sense of an infimum, for
a nonnegative prime-free sequence with the ordinary divisor estimates of
the integers through the square root and their M\"obius-twisted estimates
through \(x^{1/2-h}\). We prove \(C_*(h)=h^{-1+o(1)}\) as \(h\downarrow0\).
Pinning the smaller divisor in a complementary pair gives a lower bound
even for removal of a fixed fraction of the prime main term.
A stopped random covering of circles gives complete removal with
cap \(O(\log(1/h)/(h\log\log(1/h)))\) and least prime factor
at least \(n^{c h^2}\) on the perturbation. Both bounds apply to a
presieved Goldbach baseline. Continuum certificates also give prime-free
models of height below \(2\) for twisted exponents below \(0.13\),
of height below \(3.4\) for exponents below \(0.175\), and of height
below four for exponents below \(0.18125\).
At every fixed ordinary exponent \(\gamma>1/2\), the ordinary
and signed partner-multiple data at \(\gamma\) and \(1-\gamma-h\)
force a prime proportion tending to one uniformly over finite caps. Near the midpoint, an ordinary surplus exceeding a sufficiently large multiple of \(h\) rules out complete removal.
\end{abstract}

\section{The cap and the two estimates}
Let \(0<h<1/2\), \(\alpha=1/2-h\). For fixed \(B\ge0\) put
\[
 \begin{aligned}
 D_e(w;Q,X)&=\sum_{q\le Q}\tau(q)^B\max_J
  \left|\sum_{\substack{n\in J\\q\mid n}}\mu(n)^e w_n\right|,\\
 U(w;Q,X)&=\sum_{q\le Q}\tau(q)^B\max_{r\bmod q}\max_J
  \left|\sum_{\substack{n\in J\\n\equiv r\ (q)}} w_n\right|,
 \end{aligned}
\]
where \(J\subset[1,X]\) ranges over intervals and \(\mu^0=1\).
In the flat problem define \(C_*(h)\) to be the infimum of \(C\)
for which a single sequence \(0\le a_n\le C\), with \(a_p=0\)
for every prime, satisfies, for all fixed \(A,B\ge0\),
\begin{equation}\label{flat}
 D_0(a-1;X^{1/2},X)+U(\mu a;X^\alpha,X)\ll X(\log X)^{-A}.
\end{equation}
Constants may depend on the fixed parameters. The inequality on \(a_n\)
is pointwise on every integer. In all limits \(X\) tends to infinity
at fixed \(h\) before \(h\) tends to zero.

For the reflected problem take \(X=N\) even, \(w=\exp(\sqrt{\log N})\),
\(P_w=\prod_{p\le w,\,p\nmid 2N}p\), and put, for \(1\le n<N\),
\[
 b_n=\sg(N)\prod_{p\mid P_w}\frac{p-1}{p-2}\,
 \ind_{(n,N)=1}\ind_{(N-n,P_w)=1}
 \prod_{\substack{p\mid n\\p>w}}\frac{p-1}{p-2},
 \qquad
 \sg(N)=2\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right)
              \prod_{2<p\mid N}\frac{p-1}{p-2}.
\]
For the finitely many small \(N\) we may take the rows identically zero.
The variable \(n\) is the partner and \(N-n\) is the source.
Define \(C_*^{\rm ref}(h)\) by \(0\le a_{N,n}\le Cb_n\),
\(a_{N,p}=0\), \(D_0(a-b;N^{1/2},N)\ll N(\log N)^{-A}\), and
\begin{equation}\label{centred}
 \sum_{q\le N^\alpha}\tau(q)^B\max_{(r,q)=1}\max_J
 \left|\sum_{\substack{n\in J\\N-n\equiv r\ (q)}}\mu(n)a_{N,n}
      -\frac{1}{\varphi(q)}\sum_{n\in J}\mu(n)a_{N,n}\right|
 \ll N(\log N)^{-A}.
\end{equation}
Here and below reflected intervals are intersected with \([1,N)\).
These estimates hold along all even \(N\). We use \(b_n=\sg=1\)
in the flat case.

\begin{theorem}\label{main}
Write \(L=\log(2/h)\). For all sufficiently small \(h>0\), both
\(\mathcal C=C_*(h)\) and \(\mathcal C=C_*^{\rm ref}(h)\) satisfy
\begin{equation}\label{sandwich}
 \frac1h\exp\!\left(-H\frac{L\log\log L}{\log L}\right)
       \ \le\ \mathcal C\ \ll\ \frac{L}{h\log L}
\end{equation}
for absolute constants. In particular
\(\lim_{h\downarrow0}\log\mathcal C/\log(1/h)=1\).
The upper bound admits squarefree perturbations supported on
\(n>1\) with \(P^-(n)\ge n^{c h^2}\), \(c>0\) absolute.
The flat construction also satisfies
\(U(a-1;X^\beta,X)\ll X(\log X)^{-A}\) for each fixed \(\beta<1/2\).
\end{theorem}

The lower bound uses weaker data. Assume \(0\le a_n\le Cb_n\) and
\begin{equation}\label{weak}
 \sum_{q\le Q_e}\max_{J\subset(X/2,X)}
 \left|\sum_{\substack{n\in J\\q\mid n}}\mu(n)^e (b_n-a_n)\right|
 \ll_{A,h,C,\beta}X(\log X)^{-A},\qquad e=0,1,
\end{equation}
where \(Q_1=X^\alpha\) and \(Q_0=X^\beta\) for every fixed
\(\beta<1/2\). The reflected centre in \eqref{centred} and the flat
raw estimate in \eqref{flat} imply the respective signed tests in
\eqref{weak}. The proof is given below.

\begin{theorem}\label{stability}
For each \(0<d<1\) there are \(K(d)<\infty,\ \kappa(d)>0\) such that
\eqref{weak} at \(C\le h^{-d}\) gives, for all sufficiently small \(h\),
\begin{equation}\label{stabilityeq}
 \limsup_{X\to\infty}\frac{2\log X}{X\sg}
 \left|\sum_{X/2<p<X}(b_p-a_p)\right|\le K(d)h^{\kappa(d)}.
\end{equation}
The lower bound of \eqref{sandwich} holds for removal of any fixed
positive proportion on the indicated dyad. For any \(T\ge1\) one can
leave at most the proportion \(e^{-T}\) at the upper cap in
\eqref{sandwich}, with factor floor
\(\gg\max\{h^2,h\log(L+T)/(L+T)\}\).
\end{theorem}

\begin{theorem}[Fixed caps]\label{tables}
In the flat and reflected problems the caps in the second column are
admissible for every fixed twist strictly below the first column.
The third column gives the factor floor of the perturbation.
\[
 \begin{array}{ccl}
 \toprule
 \alpha' & C & \eta\\ \midrule
 11/100 & 1.961417 & 11/200\\
 13/100 & 1.989829 & 3/100\\
 29/200 & 3.424837 & 29/400\\
 3/20   & 3.438093 & 3/40\\
 61/400 & 3.432396 & 61/800\\
 31/200 & 3.988346 & 31/400\\
 33/200 & 3.395090 & 7/200\\
 7/40   & 3.382977 & 3/100\\
 9/50   & 3.881802 & 3/100\\
 29/160 & 3.952969 & 3/100\\
 \bottomrule
 \end{array}
\]
With the same respective floors, independent coefficient tables give
the stronger admissible caps \(3.2311635\) at \(3/20\), \(3.4017432\)
at \(61/400\), and \(3.9331625\) at \(31/200\), each for all
strictly smaller exponents. The middle bound before decimal rounding
is
\[
 \frac{379121133889496782961543}{111449078491416952307712}
    =3.401743101166\ldots .
\]
There are also models at the exact exponents \(3/8,\ 19/50,\ 23/50,\
49/100\) with caps \(75,\ 79,\ 281,\ 1352\), respectively, and with
positive floors.
\end{theorem}

The constants in \eqref{sandwich} and \eqref{stabilityeq} are
asymptotic. The finite cap assertions use separate certificates.
These certificates and the proofs cited below as the source supplement
are in the \nolinkurl{anc/} directory of this paper's record, whose
\nolinkurl{README.md} describes every file.
The earlier crossing and fixed-point construction gives cap
\(O(h^{-2})\) with the same order of factor floor, and explicitly cap
\(722\) at \(19/50\) with floor \(1/1440\) \cite{model}.
The divisor-in-an-interval theorem of Ford and the smooth signed divisor
weights of Granville, Koukoulopoulos and Maynard give the starting point
for the lower estimate \cite{Ford,GKM}. The variation bound alone gives
the lower power \(1-(1+\log\log2)/\log2\). Here the ordinary distribution
also bounds the positive conditional mass after a divisor has been selected.
For the construction we use the factorization framework of Ford and
Maynard \cite{FM} and the arithmetic transfer in \cite{ladder,model}.
In their untwisted Type~I/Type~II problem near
\((\gamma,\theta,\nu)=(1/2,0,\nu)\), \(1/3\le\nu<1/2\), Ford and
Maynard exhibit weights of order \(1/\varepsilon\) and recover a
prime lower constant \(1+O_{\varrho}(\varepsilon)\) with a divisor
bound \(\tau^{\varrho}\) \cite[Sections 2.3, 4.5 and 8.2]{FM}.
The positive mass on semiprimes in their construction contributes with
the opposite M\"obius sign from the primes it replaces. The additional
signed row here constrains that transfer of mass.
We discuss finite permutation grids and actual Goldbach rows in
Section~\ref{comparison}.

\section{The two uses of the ordinary rows}
For a list $u$ write $|u|$ for its sum and $\#u$ for its count. Set
$D_uf(x)=\prod_{v\in u}(1-\tau_v)f(x)$ with $\tau_v f(x)=f(x+v)$.
On a list of $j$ coordinates of total $y>0$ use
\[
 d\nu_{j,y}=\frac{du_1\cdots du_{j-1}}{j!\prod_{i=1}^j u_i}.
\]
The single-coordinate mass is $1/y$. On unconstrained lists use the
factorial measure $dm=\prod du_i/(j!\prod u_i)$ including its empty atom.
Sums over list lengths are understood in $\nu_y$ and $m$.

Choose a smooth compactly supported odd $B$ with $B(z)=-z$ on $[-1,1]$,
and put $g(t)=h B((t-1/2)/h)$. Write $u(n)$ for the list of normalized
prime logarithms $\log p/\log n$ on squarefree $n>1$. The complementary
identity on $J=(X/2,X)$ gives
\begin{equation}\label{bridge}
 \sum_{n\in J}\mu^2(n)(b_n-a_n)D_{u(n)}g(0)
        =\sum_{p\in J}(b_p-a_p)+O_{A,h,C}(X(\log X)^{-A}).
\end{equation}
Indeed $1/2-t=f(t)-f(1-t)+g(t)$ where
$f(t)=(1/2-t-g(t))\ind_{t<1/2}$ vanishes for $t\ge1/2-h$.
The differences of the linear function on a squarefree list are
one on the prime and zero on composites. Complementing divisors in
the reflected $f$ term costs the total M\"obius sign. Fixed-divisor
partial summation uses the interval maxima in \eqref{weak}. For the ordinary
term insert $\mu^2$ by summing $\mu(l)$ on $l^2\mid n$.
Truncate $l$ at a large power of $\log X$ and use the ordinary level
with a strict exponent margin. The discarded tail costs arbitrary
log powers by divisor moments, $b_n\ll\sqrt{\log X}$ and Cauchy's
inequality. Fixed divisor weights in errors can be inserted by the
same Cauchy argument against the trivial multiple bound.

In the flat case the raw bound also holds for the baseline
by Bombieri--Vinogradov for the M\"obius function at every strict
sub-half exponent, including nonunit classes as in
\cite[Section 5]{model}. Taking the class zero and subtracting
gives the signed part of \eqref{weak}.

For the centred reflected variant choose a prime $r\nmid N$ of
size $O(\log N)$. The reduced source class $N\bmod r^2$ has zero
signed mass by squarefreeness of the partner. Its centred estimate
gives an arbitrary log saving for the total signed mass, with at
most a $\varphi(r^2)$ loss. The restriction of the centre to units
at a general modulus differs negligibly by the presieve below $w$
and a trivial bound at prime divisors above $w$. Now take the source
class $N\bmod q$ if $(q,N)=1$. Otherwise the partner multiple
vanishes. The signed baseline estimate follows from the
M\"obius distribution in progressions and the presieve \cite{model}.

Normalize by $2\log X/(X\sg)$. At any fixed positive factor floor
$\eta$, on passage to a subsequence the $a_n$ shape measure on
squarefree partners has density $A(u)$ against $\nu_1$, with
$0\le A\le C$. The baseline has density one, including the prime
atom. In the flat case this follows by the prime number theorem on
each fixed rough simplex. For the reflected case use the rough
presieve comparison in \cite{ladder,model}; singling out the largest
residual prime permits Bombieri--Vinogradov at every presieve
modulus $e^{o(\log X)}$, and the prime-to-prime local factors give
exactly $\sg(N)$ in this normalization.

For fixed $h,C$ the contribution to \eqref{bridge} from smaller factors tends
to zero as $\eta\downarrow0$ after the integer limit. To recall the
majorant, the shifted multiplicative bounds of Henriot in their
corrected form \cite{Henriot} give
$\sum_{n<X}b_n F(n)\ll (X\sg/\log X)
\exp(\sum_{p\le X}F(p)/p)$ for the bounded nonnegative multiplicative
factors here. The source polynomial is sifted to $w$; the omitted
prime factors of its sieve contribute $\log(\log X/\log w)+O(1)$
in the upper-bound exponent and the normalization of $b$ restores
$\log w$. Use $F(p^k)=|1-\exp(it\log p/\log X)|$; its Euler exponent
is at most $2\log(2+|t|)+O(1)$. Inflating the factors below $X^\eta$
by $\max(1,1/(\eta(1+|t|)))$ costs $O(1)$ in this exponent, and
imposing at least one such factor gains
$O(\min(1,\eta(1+|t|)))$. Integrate against the rapidly decreasing
Fourier transform. Changing $\log n$ to $\log X$ in this bound changes
the rescaled Fourier envelope by $O_{h,m}((\log X)^{-1}(1+|t|)^{-m})$
on the dyad. This argument also shows absolute integrability for all
the fixed smooth profiles used below.

\begin{lemma}\label{pin}
Pin any list $V$ of distinct rough prime factors, allowing the empty
list, and exclude every further factor up to $X^b$. If
$|V|\le1/2-\sigma$ and $b/\sigma$ is sufficiently small, then
in the limiting measure for almost every pinned list
\begin{equation}\label{pin-bound}
       \int_{\min U>b} A(V,U)\,d\nu_{1-|V|}(U)\ll 1/b .
\end{equation}
The implicit constant is absolute, independent of the cap. All
pinned factors are at least the initial floor. They may exceed $b$.
\end{lemma}
\begin{proof}
Integrate against a nonnegative test of the pins and let $q$ be their
squarefree product. Upper-sieve the residual integer, omitting primes
of $q$, at sifting exponent $b$ and divisor level $\sigma/2$.
Its positive upper polynomial is valid for $a$. Each divisor term
has modulus $qe$ in a fixed strict sub-half range, so \eqref{weak} replaces
$a$ by $b_n$ with negligible total error. Fixed divisor weights
absorb the multiplicities of such decompositions. The flat upper
main is $O(X/(2q b\log X))$. For the reflected baseline it is
$O(X\sg/(2\varphi(q)b\log X))$ when $(q,N)=1$, and zero otherwise,
by the dimension-one upper sieve. In detail the local multiple density
is $1/(p-1)$ for $p\nmid N$ and zero at $p\mid N$, with a relative
$1+o(1)$ change on the polynomial pins. The product of the factors
$1-1/(p-1)$ for $p\nmid N$ up to $X^b$, with the factor at two
accounted for by coprimality, is $O(\sg/(b\log X))$. The baseline
multiple estimates used to evaluate the upper polynomial hold at
every strict subunit exponent, by the subpower presieve and elementary
counting in classes (see the calculation following the lemma). Omitting prime factors of $q$ from
the local product costs $1+o(1)$ at fixed floor. The upper-sieve
constant is absolute for $\sigma/b$ sufficiently large.
The prime number theorem gives $dm(V)$ from the remaining harmonic
weights. Nonnegative tests imply the asserted domination, with
separate treatment of the empty atom.
\end{proof}

Here are details of the comparison used in the lemma. The large-prime
factor in \(b_n\) is \(1+O((\log X)/w)\) uniformly, since each prime
exceeding \(w\) contributes \(1+O(1/w)\). Impose \((n,N)=1\) by divisors
of \(\operatorname{rad}N\) and use upper and lower fundamental-lemma
weights for \((N-n,P_w)=1\) at level \(X^\xi\), \(\xi>0\) small and
fixed relative to the strict exponent margin. When a fixed multiple
\(q\) is coprime to \(N\), the additional congruence \(n\equiv0\bmod q\)
automatically excludes the forbidden source residue at primes dividing
\((q,P_w)\). Chinese remaindering the remaining congruences costs at
most one per interval endpoint and compatible tuple. In the sum over
\(q\le X^\theta\) the total cost is
\(X^{\theta+\xi+o(1)}2^{\omega(N)}=o(X(\log X)^{-A})\) if
\(\theta+\xi<1\), including any fixed divisor weights.
The sieve parameter \(\xi\log X/\log w\) tends to infinity
faster than any fixed multiple of \(\log\log X\). The local main term
is \(|J|/q\) times \(\prod_{p\mid q,p\le w}(1-1/p)^{-1}\)
for \((q,N)=1\), up to \(1+O((\log X)/w)\), and zero otherwise.
Indeed for \(p>2,\ p\nmid N,\ p\le w\) the baseline normalization is
\((1-1/(p-1)^2)(p-1)/(p-2)=(1-1/p)^{-1}\);
at \(p\mid N\) coprimality cancels the corresponding normalization.
The tail of the singular product beyond \(w\) is \(1+O(1/w)\).
This proves the required baseline estimates with main
\(\ind_{(q,N)=1}|J|/\varphi(q)\) and permits the absolute-constant
upper sieve after pinning.

\section{A signed large-deviation estimate}
Apply a smooth dyadic partition to $g$ on both sides of its central
zero. Reflection preserves the absolute full difference. Each resulting
lower-side test $f$ is supported in
$[1/2-a_2\Delta,1/2-a_1\Delta]$, where $0<a_1<a_2$ are fixed,
$\Delta\ll h$, and
\begin{equation}\label{band}
       |\widehat f(t)|\ll_m\Delta^2(1+\Delta |t|)^{-m}.
\end{equation}
Use the Fourier convention $e^{itx}$. Put
$L=\log(1/\Delta)$, $z=\Delta/L^2$, $b=\sqrt{\log L}/L$,
and let $k$ count all parts in $[z,b]$.
In this section $V$ is the entire list of parts at most $b$.

\begin{lemma}\label{tail}
For every $\epsilon,D>0$ and $C\ll\Delta^{-D}$ there exists
$\sigma'>0$ such that
\begin{equation}\label{count}
  \int_{\substack{|V|\le1/3\\ k>(1+\epsilon)L}}
           A(u)|D_uf(0)|\,d\nu_1(u)\ll_{\epsilon,D}\Delta^{\sigma'}.
\end{equation}
\end{lemma}
\begin{proof}
Expand the differences only in the large parts. The selected group
and its complement have totals $x,1-|V|-x$. Both must be nonempty,
since otherwise the compact support gives zero before any Fourier
decomposition. With the factorials, disintegration of these two
groups in the unweighted measure gives a density at most $b^{-2}dx$,
using the Buchstab density $b^{-1}\omega(t/b)\le b^{-1}$.
There are at most $2^{1/b}$ large selections at fixed physical list.

Fix $t_0>0$ and a positive even integer $p$, and set $v_0=e^{t_0/p}$.
Bound the indicator in \eqref{count} by $v_0^{k-(1+\epsilon)L}$.
Split $f$ into real symmetric Fourier bands $F\le|t|\le2F$ and a
bounded low band. For a fixed integer $K$, condition on the counts
$n_j$ of $V$ in $[F^{-1+j/K},F^{-1+(j+1)/K})\cap[\eta,b]$,
$0\le j<K$, and put $\ell=\log F/K$.
For the measure on lists with a chosen nonempty large sublist, apply
H\"older with common density $A v_0^k$, inserting
$W=\prod_{v\in V}\min(1,Fv)$ in the first factor and
$W^{-(p-1)}$ in the $p$-th power factor. By \eqref{pin-bound} the first integral,
before the power $1-1/p$, is bounded by
\[
       O_{p,t_0}(2^{1/b}/b)\prod_j(v_0\ell)^{n_j}/n_j!.
\]
In the second integral insert $A\le C$, bound the two large-group
densities by $b^{-2}$, drop the total-size restriction on $V$, and
extend the translation variable $x$ to the real line.

In the integral of $|D_V f_F(x)|^p$ expand the even real power in
frequencies $t_1,\dots,t_p$ of sum zero. For a part $v$ the multiplier
is $Q(v)=\prod_i(1-e^{it_i v})$. The unrestricted coordinates below
$1/F$ give an exponential-factorial integral of bounded modulus,
since $|Q(v)|(Fv)^{-(p-1)}\le2^p Fv$. In the other bins the exact
factors are
\[
 \frac1{n_j!}
 \left(\int_{I_j} v_0^{\,\ind_{[z,b]}(v)}Q(v)\,\frac{dv}{v}\right)^{n_j}.
\]
At a fixed initial floor all Fourier convolutions and factorial
interchanges are justified by absolute convergence. The bounds are
uniform in the floor. Call a subset active at $j$ if
$|\sum_{i\in S}t_i|\le F^{1-j/K}$, and let $r_j$ be the dimension
of the span of its indicator vectors modulo the all-ones vector.
There are at most $2^{1+r_j}$ active subsets by projection onto
independent coordinates. For $j\ge1$ and sufficiently large $F$,
there are at most $\binom p{p/2}$ as well. Flip all negative
frequency indices in the subset, obtaining sums of positive terms
at least $F$ in an interval of length less than $F$. Their subsets
are an antichain. The bound follows by counting maximal chains in
the Boolean lattice. Write $m_r=\min(2^{1+r},\binom p{p/2})$.
Each active term costs at most $v_0\ell$. Every other term costs
$O(v_0)$ by integrating its single exponential by parts from the
bin's lower endpoint; there is at most one jump at $z$. Hence the
integral in a strict bin has modulus at most
$v_0m_{r_j}\ell+O_p(v_0)$.

A given nested chain of active sets has frequency-hyperplane volume
\[
           O_{p,K}\left(F^{p-1-\sum_{j=1}^{K-1}r_j/K}\right).
\]
Indeed select independent forms at the strictest scale, extend their
basis towards looser scales and complete to coordinates of the
hyperplane. Each independent form first selected at $j$ ranges over
$O(F^{1-j/K})$, and the other coordinates range over $O_p(F)$.
The nonzero coordinate determinant is bounded below in terms of $p$.
Also $r_j\le p-2$ for $j\ge1$ and large $F$, since otherwise the same
inverse matrix gives $|t_i|=O_p(F^{1-1/K})$ for every $i$. The first
bin uses $2^p$ with no volume restriction.

There are only finitely many chains at fixed $p,K$. Taking roots,
multiplying the two H\"older factors and summing independent counts
costs per strict bin
\[
 \exp\{(v_0\ell)^{1-1/p}(v_0m_{r_j}\ell+O_p(v_0))^{1/p}\}
       \ll_{p,t_0} \exp(v_0m_{r_j}^{1/p}\ell).
\]
Combine the volume penalty, \eqref{band}, the factor $v_0^{-(1+\epsilon)L}$,
and the cap $C^{1/p}$. Sum dyadically, taking the differentiability
index in \eqref{band} sufficiently large. The geometric costs
$2^{1/b}b^{-O(1)}$ are $\Delta^{-o(1)}$. The resulting power of
$\Delta$, multiplied by $p$, is at least
\begin{equation}\label{rank}
 \min_{0\le r\le p-2}
  \{p+1+r-p e^{t_0/p}m_r^{1/p}+(1+\epsilon)t_0-D\}
                -O_{p,t_0}(1/K)-o(1).
\end{equation}
The first bin accounts for the $1/K$ error. At bounded frequency
the tiny-factor estimate gives $O_{p,K,t_0}(C^{1/p}
\Delta^2 2^{1/b}b^{-O(1)})$, with the same count prefactor.

For $r\le p-B_0$ use $2^{1+r}$. Concavity puts the lower bound at
$r=0$ or $r=p-B_0$. Their limits before subtracting $D$ are
$1-\log2+\epsilon t_0$ and
$(2\log2-1)(B_0-1)-(1-\epsilon)t_0$. Choose $t_0$, then $B_0$,
to make both greater than $D+2$. On $p-B_0\le r\le p-2$ the
central binomial coefficient bound $O(2^p/\sqrt p)$ gives a lower
bound \(1-B_0+\log(\pi p/2)-(1-\epsilon)t_0-D+o(1)\)
after subtracting \(D\), for fixed \(B_0,t_0,D\). An even \(p\) with
\(\log p>B_0+t_0+D+O(1)\) suffices. Take \(p\) large, then \(K\) large,
and finally let $\Delta$ tend to zero. This proves \eqref{count}.
\end{proof}

\section{Pinning the lower divisor}
Write $T$ for the parts smaller than $z$, retaining only the initial
rough region. We may discard $|V|>1/3$ and $|T|>a_1\Delta/2$ at cost
$O_D(\Delta^3)$ even with the full cap. For the first assertion use
the Fourier product of the small factors and bound the factors above
$b$ by $2^{1/b}$. Their nonempty residual density is at most $1/b$.
Insert the exponential weight $e^{\theta v/b}$ for each small part,
with $\theta=\tfrac12\log(1/b)$. The indicator costs $e^{-\theta/(3b)}$,
while the additional Euler exponent is $O(e^\theta)$, and the
untilted integral is at most $2\log(1+b|t|)+O(1)$. On the all-small
lists mark one part by its fraction of the total, cancel its reciprocal,
and integrate out its length. The remaining small mass is at least
$1-b$. The negative exponent has order $L\sqrt{\log L}$.
For the second assertion the density of the nonempty parts above $z$,
weighted by $2^{\#}$ at residual total $y\ge z$, is at most
$2z^{-3}$. Mark one part by its share of $y$ and integrate the
rest without the total constraint, paying
$(2/y)\exp(2\int_z^1dv/v)$. Tilt the tiny points by $e^{v/z}$
and use the gain $e^{-a_1\Delta/(2z)}$. Mark one part on the
all-tiny lists as before. The extra Euler exponent is $O(1)$ and
$\Delta/z=L^2$. This beats all the polynomial costs of Fourier
integration using \eqref{band}.

Fix $0<\epsilon<1/2$ below. By Lemma~\ref{tail} it remains to handle
$k\le(1+\epsilon)L$. Expand the differences in the parts above $z$,
with selected group $P$ of mass $x$ and complementary group $Q$
of mass $1-|T|-x$. Their factorials arise by marking the selection.
A surviving term $D_T f(x)$ requires
\begin{equation}\label{split}
    1/2-a_2\Delta-|T|\le x\le1/2-a_1\Delta,\qquad
          |T|+x\le1/2-a_1\Delta/2.
\end{equation}
Both groups are nonempty. Also $|D_T f(x)|\le\Delta V_\Delta(T)$
with $\int V_\Delta\,dm\ll1$: use \eqref{band} and
\[
 V_\Delta(T)=c_m\int_{\mathbb R}(1+|t|)^{-m}
              \prod_{v\in T}\min(2,|t|v/\Delta)\,dt.
\]
The logarithm of the associated positive Euler integral is bounded by
$2\log(1+|t|z/\Delta)+O(1)$.

For any $0<\lambda<1$ the density at $y\in[2/5,3/5]$ of lists of
parts above $z$ having at most $\lambda L$ parts in $[z,b]$ is
\begin{equation}\label{poisson}
   \ll \Delta^{-1+I(\lambda)-o(1)},\qquad
        I(\lambda)=1-\lambda+\lambda\log\lambda.
\end{equation}
Majorize by $\lambda^{k-\lambda L}$, mark a part proportionally to
its share of $y$, and extend the residual factorial integral. The
result is at most $y^{-1}\lambda^{-\lambda L}
\exp(\lambda\log(b/z)+\log(1/b))$. The unrestricted density is at
most $1/z$.

If $P$ has at most $(1-\epsilon)L$ medium parts, pin the entire lists
$T$ and $P$ in \eqref{pin-bound}, now sifting the remaining part to $z$. By \eqref{split}
one may use the positive sieve level $a_1\Delta/4$ with parameter
$a_1\Delta/(4z)\to\infty$. Its upper is $O(1/z)$, uniformly in
the shell. The $x$-interval has length $O(\Delta)$ and \eqref{poisson} applies
to $P$. This contribution is
\begin{equation}\label{few}
       \ll\Delta^2 z^{-1}\Delta^{-1+I(1-\epsilon)-o(1)}
                        =\Delta^{I(1-\epsilon)-o(1)}.
\end{equation}
If $P$ has more medium parts, $Q$ has at most $2\epsilon L$.
Insert $A\le C$, use the unrestricted density on $P$, and apply
\eqref{poisson} to $Q$ at $1-|T|-x$. The resulting upper is
\begin{equation}\label{many}
                    C\Delta^{I(2\epsilon)-o(1)}.
\end{equation}
Since $I(0+)=1$, choose $\epsilon$ with $I(2\epsilon)>d$.
Equations \eqref{count}, \eqref{few}, and \eqref{many} give
$\int A|D_uf|\,d\nu_1\ll_d\Delta^{\kappa(d)}$ on each shell,
and the same holds for the baseline. Sum the geometric series.
One may first use finitely many shells, with $\eta<z$ on every one.
The smooth central remainder of width $\delta$ is a rescaling of a
fixed bump, since $g$ is linear there. Its baseline variation tends
to zero with $\delta$, uniformly in the floor. For instance the
second-moment estimate below with $p=2$ and $C=1$ suffices. This
also bounds the model remainder by the fixed cap times a vanishing
quantity. Remove the initial floor and let $\delta\downarrow0$ at
fixed $h,C$, before decreasing $h$. Theorem~\ref{stability}'s estimate \eqref{stabilityeq} follows
from \eqref{bridge} and the baseline prime mass asymptotic of one.

For the cited second-moment estimate omit the count condition, set
$t_0=0$, and use $p=2$ in the proof of Lemma~\ref{tail}.
Only $r=0$ is possible on strict scales. Formula \eqref{rank} before extracting
the cap gives the upper
$O((1+\sqrt C)\delta^{3/2-\sqrt2-O(1/K)-o(1)})$ on lists of small
total at most $1/3$; the exceptional argument above treats the
other lists. This proof applies directly to a central bump meeting
the midpoint, since the omission of the two empty large selections
only uses its distance from zero and one. Choose $K$ fixed large
enough for a strictly positive exponent.

\section{A quantitative lower exponent}
For some absolute $H$ the preceding proof gives, with $L_h=\log(2/h)$,
\begin{equation}\label{sharp-lower}
 C_*(h)\ge h^{-1}\exp\bigl(-H L_h\log\log L_h/\log L_h\bigr)
\end{equation}
for all sufficiently small $h$. We record the uniformity in the Fourier
moment underlying this refinement. Write $L=\log(1/\Delta)$ on a shell
and set $b=1/L$, $z=\Delta/L^2$. The exceptional $|V|>1/3$ tilt now
costs $\exp(-cL\log L+O(L))$, including its factor $2^{1/b}$.

In the first H\"older factor the integral of $2^{\# U}$ over the large
parts, conditional on $V$ of mass at most $1/3$, is $O(b^{-1-2^{25}})$.
At most 24 parts exceed $1/24$. Greedily pack the remaining large
parts into at most 25 bins of mass at most $1/12$. Each completed bin
has mass at least $1/24$. Some bin contains a twenty-fifth of their
count. Majorize by $2^{24}\sum_{P\subset U,\,|P|\le1/12}2^{25\#P}$.
Pin $V$ and $P$ in \eqref{pin-bound}, then integrate $P$ without its mass constraint.
This gives the asserted polynomial cost.

In a Fourier band use $W(v)=\min(1,2Fv)$. For $v<1/(2F)$ we have
$|Q(v)|W(v)^{-(p-1)}\le2Fv$. Treat $[1/(2F),1/F)$ as an additional
counted bin of harmonic length at most $\log2$. The bound $2^p$ on
its multiplier costs $\exp(O(1))$ after summing its counts following
H\"older. Put $K=p^2$ and enlarge the threshold for an active
subset at $j$ to $4^p F^{1-j/K}$. All inactive terms together now
cost $O(1)$ by parts, provided $v_0\le2$. In the bin estimate the
error after taking the root and multiplying the first factor contributes
$O(1)$ to the logarithm, by concavity. For $F\ge\exp(p^4)$ the
strict-bin antichain argument applies, and rank $p-1$ is excluded
by the integer inverse matrix bound with cofactors at most $p!$.
For $F<\exp(p^4)$ count the whole region $[1/F,b]$ with the crude
multiplier $2^p$ and sum counts after H\"older. Its cost is a fixed
power of $1+F$, giving total
$\ll\Delta^2 C^{1/p} b^{-O(1)}\exp(O(p^4))$ on these bands.

Enumerate just the successive basis enlargements for the strict-bin
active spans, with deterministic choices in a fixed order. At most
$p-1$ vectors and their scales are chosen, each in at most $2^pK$
ways. On every resulting region all the ranks are fixed. Bounding
its volume by imposing just those independent restrictions costs
at most $(4^p)^{p-1}$ beyond the previous power of $F$.
The inverse Jacobian in integer frequency coordinates has absolute
value at most one. Thus the basis enumeration, bin errors, first
H\"older factor and fixed Fourier constants together cost at most
$\exp(O(p^4+\log L))$. The unconstrained first bin loses $O(p/K)$
in \eqref{rank}. Twelve derivatives in \eqref{band} suffice since the growth exponent
in $F$ after taking roots is at most five.

Take even $p\asymp L^{1/20}$, $\epsilon=H_1/\log L$ for a sufficiently
large absolute $H_1$, $t_0=8/\epsilon$ and $B_0=\lceil10(t_0+5)\rceil$.
At $r=0$ and $p-B_0$ the endpoint estimates following \eqref{rank} have error
$O((B_0+t_0+1)^2/p)$. For $r\ge p-B_0$ the central binomial
estimate gives before subtracting $D$ the lower
$\log p-O(B_0+t_0+1)-O((t_0+\log p)^2/p)$. All three bounds exceed
four for large $L$ and large fixed $H_1$. Here $D=1+o(1)$ suffices.
The log cost $O(p^4+\log L)$ is $o(L/p)$, so the high-count
contribution is $O(e^{-L/p})$. In \eqref{few} and \eqref{many} the errors in the
logarithms of the density bounds are $O(\log L)$ directly from \eqref{poisson},
since $\log(b/z)=L+O(\log L)$. We have
$I(1-\epsilon)\gg(\log L)^{-2}$ and
$I(2\epsilon)\ge1-O(\log\log L/\log L)$. Under the cap
on the right of \eqref{sharp-lower} with $H$ large, the shell bounds are summable
and their total tends to zero with $h$. The cap allowed by this bound
increases as the shell shrinks, up to a harmless absolute adjustment
on the outermost shell. This proves \eqref{sharp-lower}, also for removal of a
fixed positive prime fraction.

\section{An ordinary exponent above one half}\label{offcentre}
The location of the ordinary cutoff matters even at arbitrary finite
height. We use partner-multiple tests on the difference from either
baseline. The finite cap may vary with the two levels.

\begin{theorem}\label{unbalanced}
Let \(1/2<\gamma<1\), \(r=\min(1-\gamma,2\gamma-1)\) and
\(\kappa=3/2-\sqrt2\). Suppose \(0\le a_n\le Cb_n\) for some
finite \(C\), with \eqref{weak} at every strict ordinary exponent
below \(\gamma\) and every strict signed exponent below \(1-\gamma-h\).
For \(0<h<c r\) the left side of \eqref{stabilityeq} is
\[
                      \ll (h/r)^\kappa
\]
with absolute constants, uniformly in the finite cap. For any
\(0<d\le1\), removal of a fraction \(d\) is impossible
when \(r>K_d h\). In particular near the half endpoint an ordinary
surplus \(\gamma-1/2>K'_d h\) suffices.
\end{theorem}

\begin{proof}
Write \(\beta=1-\gamma,\ \theta=\gamma+h/2\).
Choose a fixed smooth cutoff equal to one on \([-1,1]\), supported on
\([-2,2]\), and put \(g(t)=(\theta-t)\chi((t-\theta)/h)\).
Split the two tails of \(\theta-t-g(t)\) at \(\theta\).
The lower tail lies at least \(h/2\) inside the ordinary range.
After reflection the other lies at least \(h/2\) inside the signed range.
The complementary identity \eqref{bridge} therefore applies.
Reflection gives \(|D_ug(0)|=|D_uf(0)|\) for \(f(t)=g(1-t)\),
supported in \([\beta-3h,\beta+3h]\), with
\(|\widehat f(t)|\ll_m h^2(1+h|t|)^{-m}\).
At fixed \(h,C\) pass to shapes and then remove the initial factor
floor as in Section~2. We bound the rough integrals against both
\(A\) and one uniformly in this floor and in \(C\).

Set \(E=r/32,\ b_0=E/B_0,\ b_j=2^{-j}b_0\), where \(B_0\) is
a sufficiently large absolute constant, and assume \(h<b_0\).
For each finite list take the first \(j\) with
\(S_{b_j}=\sum_{u_i\le b_j}u_i\le E\). Write \(b=b_j\) and
let \(V\) contain all these small parts. Expand the differences of
the parts exceeding \(b\) by choosing a list \(P\), leaving a list
\(Q\). The integrand to be bounded is \(|D_Vf(x)|\),
\(x=|P|\). Its support requires
\(\beta-3h-E\le x\le\beta+3h\). Thus \(P,Q\) are nonempty.
The pins \(V,P\) have total at most \(\beta+3h+E\),
and adding any further pins of total at most \(E/3\)
still leaves ordinary margin at least \(2E\).
Lemma~\ref{pin} with ordinary level \(\gamma\) gives an
\(O(1/b)\) upper density for the remaining list with all parts \(>b\).
Its proof uses only this spare margin and a sufficiently large
ratio of margin to \(b\). The baseline density of a nonempty
list of parts \(>b\) at prescribed total is at most \(1/b\)
by the Buchstab recurrence. Factorial disintegration, first in the
residual \(Q\) and then in \(P\) at fixed \(x\), bounds the
contribution at stage zero by \(O(b^{-2})J_b\), where
\[
 J_b=\int_{v\le b}dm(V)\int_{\mathbb R}|D_Vf(x)|\,dx .
\]
An empty \(V\) is included. The condition \(|V|\le E\) may be dropped
after the ordinary upper sieve.

We need the following estimate, also with weight \(e^{|V|/b}\) in \(J_b\):
\begin{equation}\label{jbound}
 J_b\ll(h+b)^{1/2}h^{3/2}(1+b/h)^{\sqrt2}.
\end{equation}
First take the unweighted integral. For bands of upper frequency
\(T=2^k/h,\ k\ge0\), including the lowest interval \(|t|\le1/h\),
use the triangle inequality on the support of the original difference.
Its length is at most \(6h+|V|\). Use Cauchy's inequality with
\(\prod_{v\in V}w(v)\) in the first factor,
\(w(v)=\lambda\min(Tv,1)\), \(\lambda=\sqrt2\).
The first squared integral is \(O((h+b)(1+bT)^\lambda)\) by the
factorial exponential and its first moment.
Plancherel bounds the second square by
\(O((1+bT)^{2/\lambda})\int_{\rm band}|\widehat f(t)|^2dt\),
since
\[
 \int_0^b\frac{|1-e^{itv}|^2}{w(v)}\frac{dv}{v}
       \le (2/\lambda)\log(1+bT)+O(1),\qquad |t|\le T.
\]
Below \(1/T\) use \(|t|v\), and above it use the absolute lower
bound for \(\int_s^t\cos y\,dy/y\) on positive intervals.
Summing the bands with the rapid Fourier decay proves \eqref{jbound}.
For the exponential weight, expand
\(\prod_{v\in V}[1+(e^{v/b}-1)]\). Each additional part \(v\) in
that expansion costs at most two in the \(L^1\) norm of a difference.
The total cost is at most
\(\exp(2\int_0^b(e^{v/b}-1)dv/v)=O(1)\), proving the weighted form.

For \(j\ge1\) the preceding stage failed, so \(S_{2b}>E\).
Either \(|V|>E/3\), or the parts in \((b,2b]\) of \(P\) or of \(Q\)
have mass exceeding \(E/3\). The first possibility gains
\(e^{-E/(3b)}\) by the weighted estimate.
In the other two majorize the indicator by the number of ways to
distinguish \(n=\lfloor E/(6b)\rfloor\) parts in that shell in
the corresponding list. Their combined mass is at most \(E/3\).
If they belong to \(P\), the remaining \(P\) has positive total
\(x-\sum v\ge\beta-3h-4E/3\) and density at most \(1/b\).
If they belong to \(Q\), adjoin them to the ordinary pins \(V,P\).
The residual still has positive total and ordinary margin at least
\(2E\), so the same \(O(1/b)\) upper sieve applies.
The distinguished parts contribute \((\log 2)^n/n!\) in both cases.
The total bound at stage \(j\ge1\) is therefore
\(O(e^{-c_1 E/b}b^{-2})\) times the right side of \eqref{jbound}.
The constants are absolute; initial roughness restrictions may
always be retained up to applying an upper bound.

For \(b\ge h\), \eqref{jbound} divided by \(b^2\) is
\(O((h/b)^\kappa)\). For \(b<h\) it is \(O((h/b)^2)\).
At every stage it is thus \(O(4^j(h/b_0)^\kappa)\).
The rare-stage factors give the convergent sum
\(1+\sum_{j\ge1}4^j e^{-c_1 B_0 2^j}\), proving the assertion.
\end{proof}

\paragraph{The multiplication-table refinement.}
In Theorem~\ref{unbalanced} one can replace the bound by
\begin{equation}\label{off-ford}
 \ll (h/r)^{\delta}(1+\log(r/h))^{-3/2},\qquad
       \delta=1-\frac{1+\log\log 2}{\log 2}.
\end{equation}
Indeed \(b^{-2}J_b\) for \(b\ge h\) is the unit-scale translation
integral for a smooth bump of height and width \(y=h/b\).
For such a bump the dyadic first-moment estimate is
\(O(y^\delta(1+\log(1/y))^{-3/2})\). The proof, including the
one-sided walk bound, is in the source supplement. It restricts to
the union of the translates of the original support before splitting
into Fourier bands and uses Ford's interval-cover bound
\cite[Lemma 3.1]{Ford}. The weighted estimate follows by the same
extra-point expansion as in \eqref{jbound}.
Writing \(x=h/b_0\), a loss of at most \(O((1+j)^2 4^j)\) relative
to \(x^\delta(1+\log(1/x))^{-3/2}\) covers every scale,
including \(b<h\). This is summable against the rare-stage gains.

\paragraph{Squarefree ordinary information.}
The same bounds apply without a pointwise height restriction if the
ordinary estimates are given on \(\mu^2(a-b)\) with unit divisor
weights and the signed estimates on \(\mu(a-b)\). In particular a
polylogarithmic relative height suffices with the original raw data.
Here the rough limit may be a measure. The ordinary positive upper
sieve dominates precisely the marginals in the proof after summing
the unmarked residual. For small-factor localization, distinguishing
one prime below \(X^\eta\) and applying the positive upper sieve to a
random subset of the other small primes bounds the normalized
Fourier integrand by \(O(\eta(64+|t|)^D)+O_A((\log X)^{-A})\).
The distribution hypotheses give this uniformly in frequency, with
an absolute finite exponent \(D\). The source supplement proves the
sieve inequality and the passage to the rough marginals. To absorb
divisor multiplicities with unweighted errors, first discard
\(\omega(n)>B\log\log X\): a positive fraction of all subsets then
have product at most \(\sqrt X\) and at least \(\omega(n)/4\) factors.
The ordinary data bound their total by any prescribed log saving
if \(B\) is large enough.

Alternatively, at arbitrary nonnegative height the original raw
inputs need only the one additional scalar
\[
 \sum_{X/2<n<X}\mu^2(n)a_n\ge
 \sum_{X/2<n<X}\mu^2(n)b_n-o(X\sg/\log X).
\]
Indeed let \(Z=(\log X)^B\) and forbid all \(p^2\mid n\) for
\(p\le Z\). Two adjacent Bonferroni polynomials of degree
\(k\asymp_A\log\log X/\log\log\log X\) use distinct square
moduli \(d^2\le Z^{2k}=X^{o(1)}\) with unit coefficients.
Their baseline gap is \(O(XC^k/k!)\) up to an arbitrary log saving,
since \(\sum_p1/\varphi(p^2)<\infty\).
Thus the raw ordinary estimates determine the mass avoiding these
small squares. Its excess over the full squarefree baseline is
\(O(X(\log X)^{O(1)}/Z)\). Subtracting the assumed scalar leaves
\(o(X\sg/\log X)\) on all nonsquarefree integers at any fixed
polynomial rough floor. The Fourier localization above also applies
to raw \(a\) under the raw ordinary estimates. Each distinct prime
enters the Fourier product once on every integer, including those
with square factors. The random sieve has the same survival product,
which gives the required localization. If the scalar has normalized deficit \(e\)
instead, the rate incurs an additional \(O_\gamma(e^c)\) for an
absolute \(c>0\). On the retained low-factor-count part the same
random sieve bounds the squared Fourier integrand by a fixed power
of \(64+|t|\): tiny squared factors are still at most
\((64+2|t|)\log p/\log X\), and each medium factor costs at most four.
Cauchy's inequality at a weaker signed gap \(H\ge h\) costs
\(O(H^{-D}\sqrt e)\), to be balanced against \eqref{off-ford} at \(H\).
The high counts only require the original first-moment estimate.

The raw estimates also give the full rate for every \(\gamma>1/2\)
if \(\sum_{X/2<n<X}a_n^{1+s}\le X^{1+s\gamma/2+o(1)}\) for some
fixed \(s>0\). In particular the pointwise height may reach
\(X^{\gamma/2+o(1)}\). On any fixed rough floor, repeated primes
below \(X^{\gamma/2-\xi}\) are seen through \(p^2\).
For the collar of width \(2\xi\) in the exponent pin \(p\) alone.
Above \(X^{\gamma/2+\xi}\) there are \(O(X^{1-\gamma/2-\xi})\)
candidate integers; H\"older saves a power of \(X\).
Send \(\xi\) to zero after taking the dyadic limit.
Small-factor localization then supplies the squarefree bridge.
The supplement gives the corresponding stability under a small
surplus in the moment exponent.

For \(2/3\le\gamma<1\) even the raw ordinary estimates suffice
without any cap. At fixed initial floor write a nonsquarefree
integer as \(n=p^2m\). Below \(X^{1/3-\xi}\) pin \(p^2\). Above
\(X^{1/3+\xi}\) pin \(pm\le X^{2/3-\xi}\), leaving a rough
residual; for each \(m\) the marked prime lies in
\((\sqrt{X/(2m)},\sqrt{X/m})\), of reciprocal mass \(O(1/\log X)\).
The \(m\)-sum is over rough integers and costs a constant at fixed
floor. In the intervening band pin \(p\) alone with fixed spare
ordinary level, obtaining \(O_\eta(\xi)\). Send \(\xi\) to zero
at fixed floor. Small prime factors in the ordinary short profile
are covered by the same Fourier localization over distinct primes.
The full proof and the initial-interval version are in the supplement.

For all \(\gamma\) in a sufficiently small fixed neighbourhood of \(2/3\)
the original raw estimates, at arbitrary height, give the uniform bound
\[
 \ll h^\delta(1+\log(1/h))^{-3/2}+(1-3\gamma/2)_+ .
\]
Below two thirds only \(n=p^2m\) with squarefree \(m\) and
\(u=\log p/\log n\in[\gamma/2,1-\gamma]\) remains.
Subtract the affine function from the ordinary lower tail, then reflect
in the sum \(1-u\) of the distinct parts. With
\(a=1-3\gamma/2+h\), its complementary profile has width and height
\(O(a)\) and derivative of bounded variation uniformly in \(h,a\).
In the stopping argument begin at \(b=a\), then halve.
The distinguished pin \(p\) supplies the translation integral in its
one-prime marginal; the other selected parts have total at most \(3a\)
and the residual upper sieve costs \(O(1/b)\).
The factorial translation integral is \(O(a^2)\) for \(b\le a\)
by the Fourier proof above, also with the exponential tilt.
The regular stage cost is \(O(a^3/b^2)\); later stages gain
\(O(\exp(-c/b))\) from the failed preceding cutoff.
Thus all rough repeated-prime terms together cost \(O(a)\).
The supplement gives the full argument and the limiting order.

\paragraph{Smooth divisor tests and the complementary line.}
Put \(W_\Phi(n)=\sum_{d\mid n}\mu(d)\Phi(\log d/\log n)\) for a fixed
smooth \(\Phi\) on \([0,1]\). The same estimates bound
the absolute sum of \((a_n-b_n)W_\Phi(n)\) in the dyadic
normalization of \eqref{stabilityeq}, with constants depending on
\(\Phi\). For arbitrary height and projected ordinary data the
observable is \(\mu^2 W_\Phi\); the raw-data versions above give
\(W_\Phi\) itself. Subtract \(\Phi(\theta)\), whose divisor
difference vanishes identically, and take
\(g(t)=(\Phi(t)-\Phi(\theta))\chi((t-\theta)/h)\).
The rescaled bumps \(g(\theta+hz)/h\) have bounded smooth seminorms.
The two short tails and the translated first-moment bound
therefore apply. On rough \(p^2m\) the outstanding profile has
width and height \(O_\Phi(a)\) and derivative of uniformly bounded
variation on the required range, as above.

For any \(0<\gamma<1\) and finite relative cap \(C\), put
\(r_0=\min(\gamma,1-\gamma)\). At the ordinary and signed levels
\(\gamma,1-\gamma-h\) (every strict subexponent suffices), the bound
for \(0<h<c r_0\) is
\[
 \ll_\Phi(1+C)(h/r_0)^\delta(1+\log(r_0/h))^{-3/2}.
\]
Indeed dominate the initial rough measures in sum by
\((1+C)\nu_1\). At each stage, including after the shell marks,
the nonempty residual has baseline density at most \(1/b_j\);
this replaces the ordinary pin. Both required positive totals
follow with \(E=r_0/32\). The remaining translation integral
and stopping sum are unchanged. The supplement gives the
arithmetic details. For one bounded flat sequence satisfying the
ordinary and signed data through all powers strictly below
\(\gamma\) and \(1-\gamma\), take \(\Phi(t)=(1-t)^k\) and then
\(h\downarrow0\). This gives
\(\sum_{n\le x}a_n\Lambda_k(n)\sim kx(\log x)^{k-1}\) for each fixed
\(k\ge1\). Flat initial-interval estimates at every large argument
suffice: a grid with \((\log X)^D\) points gives the dyadic interval
maxima at every smaller exponent by boundedness. The strict
supercomplementary question appears in Ford \cite{Ford05}, who
attributes the signed condition to Hooley. The closed-line moment
conclusion with exact-power interval-maximal inputs and examples
of deficits strictly below the line were obtained earlier in
unpublished work of the author.
Here the modulus from below also applies to smooth divisor tests.

\paragraph{A partial converse on the integers.}
There are flat sequences of height at most two whose deficit is at
least \(h/2\) at the levels of Theorem~\ref{unbalanced}, for all
\(0<h<\min(1-\gamma,1/2)\). Put \(\alpha=1-\gamma-h\).
Choose a nonnegative smooth \(v\) compactly supported in
\((\alpha,1-\gamma)\), with integral one and
\(\|v\|_\infty<2/h\). Write
\[
 M(n)=\sum_{p\mid n}\frac{\log p}{\log n}
             v\!\left(\frac{\log p}{\log n}\right),\qquad
 a_n=1+(h/2)\lambda(n)(1-M(n))
\]
for \(n>1\), with \(\lambda\) Liouville's function.
Then \(0\le a_n\le2\) and \(a_p=1-h/2\).
For the ordinary discrepancy, each marked prime in a dyad has
\([p,d]\le X^{1-c}\) when \(d\le X^\gamma\), by the strict upper
support. On its multiples complete multiplicativity and the prime
number theorem for \(\lambda\) give every logarithmic saving,
also with the smooth weight by partial summation.
For the twisted discrepancy \(\mu\lambda=\mu^2\).
At \(d\le X^\alpha\) the marked prime cannot divide \(d\) on the
central dyad. For squarefree \(d\), squarefree multiples of \(pd\)
have main density \(\zeta(2)^{-1}\prod_{\ell\mid pd}(\ell+1)^{-1}\)
and interval error \(O(\tau(pd)\sqrt{X/(pd)})\), by square
inversion. At each spatial argument \(z\) the sum of the marked
weights divided by \(p+1\) equals \(1+O_A((\log X)^{-A})\)
by the prime number theorem. The interval errors save a power on
summing over the strict subunit product range; at nonsquarefree
\(d\) the signed terms vanish. These checks allow every fixed
divisor weight and both stated endpoints. With \(v\) approaching
the constant density on its support, the same proof gives every
deficit below \(h/(1-h)\) for \(h<1/2\) by rescaling
\(1-M(n)\).

\paragraph{Exact determination of smooth tests in the flat case.}
Fix \(0<\gamma,\alpha<1\) with \(\gamma+\alpha<1\). Assume the
partner-multiple estimates \eqref{weak} with \(b_n=1\) at every
strict ordinary exponent below \(\gamma\) and every strict signed
exponent below \(\alpha\). All bounded flat sequences with these
estimates have dyadic \(W_\Phi\) discrepancy \(o(X/\log X)\) exactly when
\(\Phi\) is constant on \([\gamma,1-\alpha]\). Each failure has a
witness of height at most two. For sufficiency subtract the
constant and approximate by two tails strictly inside the respective
levels. Smoothness and flatness at both endpoints give convergence
in every fixed smooth norm; the flat absolute Fourier majorant
controls the normalized discrepancy in such a norm.

For necessity when \(\gamma\ge\alpha\), replace the perturbation in
the preceding construction by \(\lambda(n)(\int w-\sum_{p\mid n}u_pw(u_p))\),
where \(u_p=\log p/\log n\) and \(w\) is a small smooth signed bump
in \((\alpha,1-\gamma)\). Its normalized response on \(W_\Phi\)
equals \(\int w(u)\Phi'(1-u)\,du\). For \(\Phi(t)=(1-t)^k\)
expand over ordered positive compositions of \(k\).
The signed integral on unmarked squarefree shapes is
\(k[z^k](1-z)\). With a marked interior prime of exponent \(u\)
the remaining composition of degree \(K\) contributes
\([z^K](1-z)\), leaving the marked marginal \(ku^{k-1}\) for \(k\ge2\)
and zero for \(k=1\). Polynomial approximation gives the smooth
identity. When \(\gamma<\alpha\), exchange the inputs and multiply
the perturbation by \(\mu(n)\). Squarefree projection preserves the
strict ordinary exponents, and complementing divisors reflects the
test. The response is now \(-\int w(u)\Phi'(u)\,du\) for a bump on
\((\gamma,1-\alpha)\). The supplement gives the disintegration and
the two strict support checks.

Writing \(\Delta_k\) for the dyadic normalized discrepancy of
\(\Lambda_k(n)/(\log n)^k\), the upper argument also gives
\(\Delta_k-k(1-\theta)^{k-1}\Delta_1\) an additional factor \(h\)
in the limiting absolute bound. Indeed subtract the affine Taylor
polynomial of \((1-t)^k\) at \(\theta\) before smoothing. More
generally, a degree-\(m\) Taylor subtraction gains \(h^m\).
Conversely, bumps with \(m\) vanishing moments preserve the first
\(m\) generalized Mangoldt means and change the next normalized
one by a nonzero constant times \(h^{m+1}\) at height two.

\section{Necessary factor sizes and counts}
These two restrictions are uniform in the height. Consider a
hard-floor limiting shape with deviation \(F=A-1\ge-1\). Let
\(W_\eta(y)\) denote the density of the lists of total \(y\) with
all parts at least \(\eta\), and \(W_\eta^o(y)\) its odd-count
portion. Then
\begin{equation}\label{floor-forcing}
  1-A((1))\le 2\int_{1/2-h}^{1/2}(1/2-x)W_\eta(x)W_\eta^o(1-x)\,dx.
\end{equation}
Indeed the full divisor difference of \(l(t)=1/2-t\) is one on the
prime and zero on composites. Expand its integral against \(F\).
All lower-half sublists contribute zero by their ordinary rows.
In every upper-half term pin the complementary list, of mass \(x\).
The multiplier becomes \(-(1/2-x)\) times the residual cycle sign.
The signed rows remove \(x\le1/2-h\). For each remaining pin the
ordinary residual integral is zero, so the signed integral equals
minus twice its odd part and is at most \(2W_\eta^o(1-x)\). This
proves \eqref{floor-forcing}. Only the negative part of \(F\)
needs the stated floor, since pinning a smaller part leaves a
nonnegative integrand with zero ordinary row.

The exponential convolution for rough parts gives
\(W_\eta(y)=\eta^{-1}\omega(y/\eta)\) and
\(2W_\eta^o(y)=W_\eta(y)+\rho(y/\eta-1)/y\) for \(y\ge\eta\),
with \(\omega,\rho\) the Buchstab and Dickman functions. Both
densities in \eqref{floor-forcing} vanish below \(\eta\).
The divisor difference of a constant gives the further balance
\(\int_{\alpha<|P|<1/2}R_1F(P)\,dm(P)=0\).
Here \(dm(P)\) is the factorial measure on the pinned list and
\(R_1F(P)\) its signed residual. Its lower bound is
\(-2W_\eta^e(1-|P|)\) by the even part of the same ordinary row.
Consequently for any \(\alpha\le m\le1/2\) the deficit is at most
\[
 2\int_\alpha^{1/2}W_\eta(x)
    \big[(m-x)_+W_\eta^o(1-x)+(x-m)_+W_\eta^e(1-x)\big]\,dx .
\]
At the midpoint \(\int |x-m|dx=h^2/4\). Since
\(2W_\eta^{o,e}(y),W_\eta(y)\sim e^{-\gamma_E}/\eta\) uniformly
on compact positive \(y\)-intervals, removal of a fixed fraction
\(d>0\) requires
\[
             \eta\le (e^{-\gamma_E}/(2\sqrt d)+o(1))\,h .
\]

There is also a restriction on factor counts, even with an
arbitrarily small positive floor. Suppose \(F_-\) vanishes on lists
with more than \(K\) parts. For fixed \(0<c<2\), if
\(K\le c\log(1/h)\), the missing prime proportion is
\(O_c(h^{2I(c/2)-o(1)})\), where \(I(t)=1-t+t\log t\).
To see this use the lower-half shells in \eqref{band} and their
reflections. Put \(z=\Delta/L^2\) and let \(T\) comprise all parts
at most \(z\). On the support of \(F\), \(\#T\le K\) almost everywhere:
pinning \(K+1\) such parts has total less than half and leaves a
nonnegative integrand with zero row. In \eqref{split}, after
pinning \(V=(T,P)\), any further \(K+2\) such parts still leave
the total below half for small \(h\). Use the even Bonferroni
upper polynomial of degree \(2\lceil K/2\rceil\) for the event
that the residual has no part at most \(z\). Its integral against
\(F(V,\cdot)\) is zero by the ordinary rows. It majorizes the
indicator on positive deviations and is exact on the negative
ones, where at most \(K-\#V\) factors remain. Thus
\[
 \int_{\min Q>z}|F(V,Q)|\,d\nu_{1-|V|}(Q)
       \le 2\sum_{j\le K-\#V}\nu_{j,1-|V|}(\min Q>z).
\]
For \(0<\lambda<1\), marking one part by its share gives the
\(\lambda^{\#}\)-tilted baseline density of lists above \(z\)
at total \(y\) at most \(\lambda z^{-\lambda}/y\).
Apply this to \(P\) and the baseline residual; their combined count
is at most \(K\). The interval for \(|P|\) costs \(O(\Delta)\),
and the tiny-factor Fourier bound following \eqref{split} costs
\(O(\Delta)\) after integration. A shell is therefore
\(O(\Delta^{2-2\lambda}L^{4\lambda}\lambda^{-K})\).
Sum the dyadic series and choose \(\lambda=c/2\). The central
remainder vanishes at each fixed floor and height before the
uniform estimate is taken. In particular a fixed positive deficit
requires negative deviations on lists of at least
\((2-o(1))\log(1/h)\) factors. It also requires positive
deviations on at least \((1-o(1))\log(1/h)\) factors: if \(F_+\)
vanishes above count \(k\), pinning \(k+1\) parts of total below
half shows that \(F\) vanishes above count \(2k+1\) almost everywhere.

\section{Cycle sizes and the two residual rows}\label{cycles}
On the simplex $u_1+\cdots+u_j=y$ use
$d\nu_{j,y}=du_1\cdots du_{j-1}/(j!\prod u_i)$; the one-part mass
is $1/y$. For a smooth symmetric shape $F$ of total one the two rows
at an observed list $v$ of total $t$ are
\[
  R_e F(v)=\sum_{j\ge1}(-1)^{ej}\int F(v,u)\,d\nu_{j,1-t}(u),
   \qquad e=0,1 .
\]
We require $R_0=0$ through $1/2$, $R_1=0$ through $\alpha$, both with
a positive margin. On squarefree $n$ insert its normalized prime
logarithms in $F$ and use $a_n=1-F(n)$; take $a_n=1$ elsewhere.
The arithmetic lifting theorems in \cite{model} apply to smooth
finite shapes with a positive factor floor and these row identities,
including after multiplication by the reflected presieve. Thus a shape
with prime value $F((1))=1$ and $1-C_h\le F\le1$ suffices.

Given positive labelled lengths of sum one, group them into cycles
of an independent uniform permutation. The mass $u_C$ of a cycle is
the sum of its labels' lengths $a_i$. Define
\[
  H(C)=\#\{i\in C:u_C>1/2,\ u_C-a_i\le1/2\},\qquad
  f=1-\sum_C H(C).
\]
For fixed lengths at most $b$, an observed collection of cycles with
mass strictly below $1/2$ has no mark. In a uniform ordering of the
remaining labels exactly one prefix first exceeds $1/2$. For a set
$T$ of $l$ out of $k$ residual labels the probability of its giving
that prefix is $H(T)/(l\binom{k}l)$, while its probability of being
a cycle in the residual permutation is $1/(l\binom{k}l)$.
Thus the conditional mean of $f$ is zero. If the observed mass is
less than $1/2-2b$, at least two labels remain even after prescribing
a marked residual cycle of mass at most $1/2+b$. The mean of
$(-1)^{\#\text{cycles}}$ is zero on a symmetric group of degree
at least two. This gives the signed conditional identity. Choosing
ordered observed cycles and disintegrating in their sizes gives the
two physical row identities as in \cite[Section 1]{model}. To include
the ordinary endpoint, discard a small open strip about every
proper half-subset sum of the labels before the final permutation.
This retains an ordinary margin.

\section{The last split}
Put one circle at each physical size $u_i$, with arclength of total one.
Sample iid uniform points on their union. A configuration succeeds when
every circle is occupied and all cyclic gaps are at most $s$, where
$4s<h$ for the two-pass argument. The explicit construction below uses $3s<h$. Let $E_m$ mean that every circle is occupied at time $m$,
at least one gap exceeds $s$, and the next point gives success.
The events are disjoint. On the single circle their union has probability
one, since eventual coverage has probability one. Given occupation,
the conditional probability of $E_m$ is the symmetric function
\begin{equation}\label{last-split}
 J_m(a)=\sum_{i=1}^m\ind_{a_i>s}(2s-a_i)_+
                      \prod_{j\ne i}\ind_{a_j\le s}.
\end{equation}
The new point must split the unique long gap into two pieces of size
at most $s$. The maximum initial atom on the support is $2s$.

Take the uniform simplex law on $m$ labelled lengths, multiply by
$mJ_m$, and group them by a uniform permutation. The resulting
unsigned physical density relative to $\nu_{j,1}$ equals $\Pr_u(E_m)$.
Indeed for cyclic group sizes $l_1,\ldots,l_j\ge1$ the factor from
the permutation with its cycles in uniform order is $1/(j!\prod l_i)$.
The labelled atom density after multiplying by $m$ is $m!$.
Each group has fibre volume $u_i^{l_i-1}/(l_i-1)!$. Division by the
physical reference density gives the multinomial weights
$m!\prod_i u_i^{l_i}/l_i!$. Conditional on those occupancies,
the gaps rooted at a uniformly named point on each circle are independent
uniform simplexes of those totals. For one point the gap is the whole
circle. The same calculation holds with any additional statistic of
the oriented labelled cycles after uniform labelling and rooting;
in particular it holds with independent marks on the sample points.
Multiplication by $f$ therefore gives a signed density bounded above
by the disjoint-event sum, uniformly on all physical lists. The prime
has no mark.

A circle of length $u>s$ can be divided into $\lceil2u/s\rceil$ equal
arcs of length between $s/3$ and $s/2$. A gap longer than $s$ contains
one entire such arc. There are at most $3/s$ arcs in total. Hence
\begin{equation}\label{cover}
   \sum_{m\ge n}\Pr_u(E_m)
          \le \min(1,3s^{-1}e^{-ns/3}).
\end{equation}
Since at most $m$ atoms can be marked, \eqref{cover} alone bounds the expected
number of marks by $O(s^{-1}\log(2/s))$, uniformly in $u$.
The first arrival at full coverage on a multi-circle list can instead
be a first hit on a small empty circle. Excluding that possibility in
\eqref{last-split} supplies a quantitative reserve. If a specified circle has
length at most $s/16$, it is empty at $n=\lceil15s^{-1}\log(1/s)\rceil$
with probability at least $(1-s/16)^n\gg s^2$. All long circles are
already covered at time $n$ outside an event of probability $O(s^4)$
by the same arc test. On their intersection no counted transition ever
occurs. Consequently $\sum_m\Pr_u(E_m)\le1-c_0s^2$ on such lists,
for small $s$.

\section{Ordering the contractions}
Take $s=h/32$. Attach two independent continuous uniform priorities
to each original outgoing slot, independently of the lengths and
permutation. Initially each labelled atom is a path. In a pass at
threshold $b$, visit the current pass's initial outgoing slots in its
priority order. When the source path has mass at least $b$, skip the slot.
Otherwise disclose the target. Discard on closure, and on a merger
attach the short source before its target. Only the outgoing slot that
was queried is removed. A skipped path stays above threshold.
A finished pass leaves all paths of mass at least $b$. On the full
cycle a disclosure cannot close a proper path, and the path of mass
one would never be queried. At every stop the residual permutation
of path heads is uniform conditional on the priorities, lengths and
disclosed edges. Indeed every bijection of the remaining slots to
heads has one extension and all were equiprobable. This argument
only requires that the next query and each stop use disclosed information.
All retained histories preserve the physical circle sizes.

\begin{lemma}\label{witness}
Suppose the starting paths have mass at most $B\ge2b$. A path which
first exceeds $B+D$ requires at least $r=\lfloor D/b\rfloor$ distinct
boundary points in a single arc of length at most $B+D+b$. Read in
backward spatial order, their priorities are increasing.
\end{lemma}
\begin{proof}
Trace the target of the overflowing path backwards to when its persistent
constituent first reached $b$. It was an initial path, or two paths of
mass below $b$ had just merged. It then had mass at most $B$.
Since becoming ineligible as a source, it has only grown on its
incoming side by paths of mass below $b$. The successive boundaries
erased there occur in the order of the queries. Their spatial
order is unchanged by earlier contractions inside incoming paths.
\end{proof}
In the applications $B+D\ge3s$ and $B+D+b\le7s$. On circles
of circumference above $B+D$ cover every possible witness arc by
one of $O(1/s)$ deterministic arcs of length at most $9s$.
Use a mesh of spacing at most $s$ on long circles and each whole
short circle when necessary. For $n$ iid points, the probability
of a witness among the first $m\le n$ points is at most
\begin{equation}\label{arc-prob}
    O(r/s)\binom nr(9s)^r/r!
        \le O(r/s)(9e^2ns/r^2)^r.
\end{equation}
In a fixed covering arc, choose the point labels and use independence
of positions and priorities. At most $r$ cyclic rotations of their
order qualify, including where the arc is the whole circle.
Enlarging the set of points preserves the existence of the ordered
subset, even when the preceding pass has erased some slots. Assign
priorities to the whole infinite iid sample to couple all $m$.

For the first pass take $b=c_1s\log L/L$. End the pass immediately
after a merger first exceeds $3s$, keeping its result. All its paths
are then at most $4s$. On normal completion there are at most $1/b$
paths. An early stop requires \eqref{arc-prob} with $B=2s$, $D=s$.
For $m\le n_1=\lceil30L/s\rceil$, the logarithm of the power on the
right is $-(1/c_1+o(1))L$; the prefactor has logarithm $(1+o(1))L$.
Take $c_1$ small. The probability bound is $O(s^4)$ uniformly on
every physical list. Since the events $E_m$ are disjoint, the expected
number of marks at early stops with $m\le n_1$ is at most $O(n_1s^4)$.
For $m>n_1$ the maximum cost $m$ has total expectation $o(1)$ by
\eqref{cover} and summation by parts. Altogether the expected number of marks
is at most $1/b+O(1)$, also after any subsequent contractions or
discarding, since their number is always bounded by the number of paths
at the end of the first pass.

Keep only $m\le M=\lceil K h^{-2}L\rceil$. Carry out a second pass with
the fresh independent order, now at threshold $b'=c_2h^2$, discarding
if a path exceeds $6s$. A discard on the prime requires \eqref{arc-prob} with
$B=4s$, $D=2s$, $r=\lfloor 2s/b'\rfloor$, and $n=M$.
Since $Ms/r^2=O(Kc_2^2h L)$, this loss is bounded by
$\exp(-(1/(16c_2)+o(1))L/h)$. The second round uses only a subset of the
original boundary points; \eqref{arc-prob} majorizes by the entire independent
second marked sample. The prime loss from $m>M$ is bounded by \eqref{cover}.
Given any fixed $A_0$, choose $K$ large and then $c_2$ small so that
the combined losses are $o(s^2e^{-A_0L/h})$. All retained paths now
have lengths in $[c_2 h^2,6s]$. The signed margin follows from $12s<h$. The constants in these two
passes are absolute. The explicit moderate-gap caps below use a separate
stopping-time estimate.

\section{Smoothing, correcting and lifting}
For fixed $h,M$ there are finitely many discrete priority orders
and disclosure histories. On each retained history approximate its
nonnegative atom density from below by a smooth compactly supported
density in the interior of its defining length conditions. Insert
the smooth proper half-subset mask on the final paths. All excluded
comparison and half-subset walls have prime measure zero, since
each is a nontrivial affine equality on the original simplex.
Symmetrize the labels. At fixed $h$ the additional prime loss can
be made arbitrarily small. The cutoffs use only the history, so the
residual permutation is still uniform. Projecting the compactly
supported density onto the path lengths and then onto cycle lengths
preserves smoothness, by fibre integration for each linear grouping.
The conditional identities in Section~\ref{cycles} give exact zero rows on
open neighbourhoods of both required ranges. In particular when an
observed total is close to half all contributing shapes vanish.
The signed density $F$ is bounded above by the original unsigned
event density, and its negative part by the estimated mark cost.

Use the fixed-point correction of \cite[Section 3]{model}, with an
odd number $k\asymp h^{-1}$ of nearly equal atoms large enough that
$1/k+1/(10k^2)<s/16$. The inequalities in that proof improve when
$kh$ is increased. Its shape $H$ has the same zero rows, prime
value one and norm at most $\exp(A_0L/h)$ for an absolute $A_0$.
All factors are $\gg h$ and every nonprime in its support has a part
of size at most $s/16$. Choose $K,c_2$ for this $A_0$ and then smooth
sufficiently closely. The prime deficit $e=1-F((1))$ satisfies
$e\|H\|_\infty<c_0s^2/2$. Thus $F+eH\le1$ everywhere, has exact
prime value one, and its negative bound increases by less than one.
This proves the upper bound and factor floor in Theorem~\ref{main}.

For a prescribed surviving prime fraction $e^{-T}$, $T\ge1$, the same
cap permits a factor floor
\[
 \gg \max\bigl\{h^2,\ h\log(L+T)/(L+T)\bigr\}.
\]
Indeed take $M=\lceil K(L+T)/s\rceil$ and use second threshold
$c s\log(L+T)/(L+T)$. In \eqref{arc-prob} we have $Ms=O(L+T)$ and
$r\asymp (L+T)/(c\log(L+T))$. The exponent in the power is
$-(2/c+o(1))(L+T)$ when $r=\lfloor2s/b'\rfloor$. With $K$ large
and $c$ small the truncation and second-pass losses together are
smaller than $e^{-T}/2$. The first pass keeps early stops and
smoothing at fixed $h,T$ costs arbitrarily little. No final correction
is needed. Use the exact theorem whenever its floor is larger.

\paragraph{Additional divisor ranges and ordinary surplus.}
At the cap and floor of Theorem~\ref{main}, one can also suppress the
perturbation whenever a nontrivial proper divisor has logarithmic size in any
prescribed compact \(E\subset[0,1/2]\) of measure
\(\le\exp(-K/h^2)\), for a sufficiently large absolute \(K\).
This strengthens the cap in the analogous assertion of \cite{model}.
Indeed on any stopped history with \(k\le1/\eta\) paths, a designated
proper \(j\)-element subset forms a residual cycle with probability
\(1/(j\binom{k}{j})\ge1/(k2^k)\); a full cycle has probability \(1/k\).
If a path subset has total in \(E\), designate one such subset.
The unsigned physical image is dominated by the factorial baseline.
On lists of floor \(\eta\), its mass with a marked proper cycle in
\(E\) is at most
\(\int_{E\cap[\eta,1-\eta]}W_\eta(1-t)\,dt/t\le\eta^{-2}|E|\).
Thus masking all such histories costs the prime at most
\(2^{1/\eta}\eta^{-2}|E|\), uniformly in the number of pre-contraction
points. At \(\eta=c h^2\) this loss fits the final correction above.
Masking the correction itself costs \(O(2^k k^3 |E|)\) of its prime
value under the conditioned displacement law of \cite{model}.
The original margins and smoothing are retained.

In particular the ordinary multiple exponent can reach
\(1/2+\exp(-K/h^2)\) at signed exponent \(1/2-h\) with complete
removal and the stopped cap. Mask a short interval just below half;
complementation also kills the perturbation just above half.
For each fixed surviving fraction in \((0,1)\) the positive ordinary
surplus can reach \(\exp(-K_d L/(h\log L))\), by using the larger
partial-removal floor and the same mask. The full partial formula
and limiting order are in the supplement.

The large norm of the fixed-point correction is necessary for its
support. Let \(H((1))=1\), give \(H\) zero ordinary rows below
\(\gamma\) and floor \(\eta\), and require every composite in its
support to have a part in \(I\subset[\eta,b]\).
Write \(Z\) for the count of such parts and \(J=\int_I du/u\).
For \(mb<\gamma,\ (m+1)b<1\) all
\(\int H\binom Zj\,d\nu_1=0\), \(0\le j\le m\), by marking.
The alternating sum leaves the prime and the tail \(Z>m\).
On this tail \(\binom{Z-1}m\le\binom Z{m+1}\), whose integral
over the floor-restricted baseline is at most
\(J^{m+1}/(\eta(m+1)!)\). Thus
\(\|H_+\|_\infty\ge\eta(m+1)!/J^{m+1}\) for odd \(m\),
and the same lower bound holds for \(\|H_-\|_\infty\) for even \(m\).
For the \(k\) almost-equal correction atoms, \(J\asymp1/k\).
Consecutive parities at \(m=k/2+O(1)\) give
\(\log\|H_\pm\|_\infty\ge(1-o(1))k\log k\) separately. This
matches the order of the available logarithmic upper bound.

\subsection*{The limitation of a single positive kernel}
For a nonnegative integrable kernel $K$ supported in $[\eta,b]$,
$0<\eta\le b<1$, put $B(t)=t\sum_{j\ge1}K^{*j}(t)/j$.
Suppose $B\le1$ on $(0,1)$. Even at a single total a product of these
unsigned cycle densities has the restriction
\[
  B(1)\le \bigl(1-\rho(b/\eta)\bigr)^{\lceil1/b\rceil-1}<1,
\]
where $\rho$ is the Dickman function. To see this put
$S(t)=1-\int_0^t K$. Logarithmic differentiation of
$\widehat S=(1-\widehat K)/p$ at large real Laplace variable $p$
gives $tS=(1-B)*S$ since $\widehat B=-\widehat K'/(1-\widehat K)$.
On $[0,\eta]$, $S=1$. Comparison with
$t\rho(t/\eta)=(\ind_{[0,\eta]}*\rho(\cdot/\eta))(t)$ gives
$S(t)\ge\rho(t/\eta)$ through one. The Volterra operator has
nonnegative kernel, and after the initial interval its iterates are
bounded by $\eta^{-j}/j!$. Hence the mass deficit
$\delta=1-\int K$ is at least $\rho(b/\eta)$. Marking one atom
gives $B=tK+K*B$; beyond $b$ each iteration costs the factor
$1-\delta$. At total one we may iterate at least
$\lceil1/b\rceil-1$ times, proving the bound.

If $1-B(1)\le e^{-T}$, $T\ge1$, then $\rho(b/\eta)\ll b e^{-T}$
for small $b$. Iterating $\rho(x)\ge\rho(x-1/2)/(2x)$ gives
$\rho(x)\ge e^{-O(x\log(2+x))}$. Thus
$\eta\ll b\log V/V$, where $V=T+\log(2/b)$.
The inverse kernel of \cite[Section 4]{model} attains this order:
use its dimensionless lower cutoff $\log V$, scale $W=D V/b$,
and a smooth upper cutoff between $0.9b$ and $b$. The bound on
the lost prime mass there is
$\exp(O(\sqrt V\log V+\log W)-c Wb)$, in addition to $e^{-W}$.
Choose $D$ large. This proves matching orders for the single kernel
with this individual-size upper. Qualitatively $B(1)<1$ also holds
with no positive lower floor: $\int_0^aB(t)dt/t$ is finite for small
$a$ by summing the convolution series. At a hypothetical first zero
$t_0$ of $S$ the integral $(1-B)*S(t_0)$ would be strictly positive
from arbitrarily small positive arguments of $1-B$. Thus $S(b)>0$.

The exact exponential rate can be expressed using the classical step
inverse \(k(t)=-\rho'(t/\eta)/\eta\), used in the modified
Liouville construction of \cite[Section 9]{FM}. Its cycle density is
\(\ind_{t\ge\eta}\), and its renewal measure is
\(\delta_0+\eta^{-1}\omega(t/\eta)dt\). Set \(K_0=k\ind_{t\le b}\),
\(r=b/\eta>2\), and define \(s>0\) by
\(\int_0^b e^{st}k(t)dt=1\). Then \(\int_0^b e^{st}K(t)dt\le1\)
for every admissible \(K\), with equality only for \(K_0\).
Indeed put \(E=\delta_0+E_+
=\exp_*(\ind_{[\eta,b]}(1-B(t))dt/t)\).
On \([0,b]\), the convolution logarithm gives
\(\delta_0-K=(\delta_0-k)*E\), identifying densities with measures.
Thus the addition to the tilted \(k\)-mass is
\[
 \int_{(0,b]} e^{sv}
   \left(\int_0^{b-v}e^{su}k(u)du-1\right)E_+(dv)\le0 .
\]
The integrand is strictly negative. Equality forces \(E_+=0\) there.

The tilted renewal equation beyond \(b\) now gives
\(B_K(1)\le e^{-s(1-b)}\). For \(K_0\) the tilted kernel has
mass one. Its original cycle density equals one on \([\eta,b]\)
and \(1-tk(t)\) on \((b,b+\eta)\), since a deleted atom in this
latter range leaves a residual shorter than \(\eta\).
Stop the tilted recurrence when the residual first falls below
\(b+\eta\). For \(1>b+\eta\) this gives
\[
 (1-\rho(r-1))e^{-s(1-\eta)}
       \le B_{K_0}(1)\le\sup_K B_K(1)\le e^{-s(1-b)} .
\]
Here \(s\sim e^{-\gamma_E}\rho(r)/\eta\) as \(r\to\infty\):
the lost mass is \(\rho(r)\), the truncated first moment is
\(\eta\int_0^r\rho-b\rho(r)\sim e^{\gamma_E}\eta\),
and \(sb=O(r\rho(r))=o(1)\).

In fact
\[
 -\log\sup_K B_K(1)\sim e^{-\gamma_E}\rho(r)/\eta
            \qquad (b\to0,\ r\to\infty).
\]
The sandwich proves this whenever \(s\) stays away from zero.
For \(s\to0\), mark one deleted atom at total one to bound
\(1-B_{K_0}(1)\) by
\(k(1)+\int_b^1 k(v)\eta^{-1}\omega((1-v)/\eta)dv\).
On \(v\le1/2\) the renewal density is uniformly
\((e^{-\gamma_E}+o(1))/\eta\). The rest is negligible by
\(\omega\le1\) and
\(\rho(1/(2\eta))=o(\rho(r))\), using
\(x\rho(x)\le\rho(x-1)\). This gives the matching leading
constant even for vanishing loss. Smooth approximations from below
retain the upper and approximate the truncated density at one.
Since \(-\log\rho(r)\sim r\log r\), the largest floor
at prime error \(e^{-T}\) is \((1+o(1))b\log V/V\),
\(V=T+\log(1/b)\), uniformly along \(T\ge1\).

\subsection*{The mean length without a hard lower cutoff}
The preceding order of magnitude also limits the mean atom length,
even allowing lengths arbitrarily close to zero. For
\(K\ge0\) supported on \((0,b)\) with \(B\le1\) through one and
\(B(1)\ge1-e^{-T}\), the supremum of \(\int tK(t)\,dt\) is
\[
           (e^{\gamma_E}+o(1))\,b\,\log V/V,\qquad
                 V=T+\log(1/b).
\]
This holds uniformly along \(T\ge1,\ b\downarrow0\). Here is a
Poisson comparison giving the leading constant. Put \(G=1-B\).
The first-zero argument above gives \(\delta=S(b)>0\). Since
\(B=tK+K*B\), the subprobability convolution beyond \(b\) propagates
\(B\le1\) to every total. Put
\(\eta_0=b\exp(-\int_0^b B(t)dt/t)\), \(M=e^{\gamma_E}\eta_0\).
Let \(X\) be the total of the Poisson process with intensity
\(\ind_{(0,b)}G(v)\,dv/v\). As measures on the positive half-line,
\[
 S(t)\,dt=M\,\mathcal L(X)*
      \exp_*\!\left(\ind_{v>b}G(v)\,dv/v\right).
\]
Indeed both Laplace transforms have logarithmic derivative
\(-\widehat G(p)\). Their leading terms as \(p\to\infty\) are
\(1/p\), by \(\int_0^b(1-e^{-pv})\,dv/v=\log(pb)+\gamma_E+o(1)\).
The measure \(M\mathcal L(X)\) thus has a density \(H=S\) up to
\(b\), and \(H\le\delta\) beyond \(b\). The Poisson transform
gives \(tH=(\ind_{(0,b)}G)*H\); hence
\(\sup_{[jb,(j+1)b]}H\le\delta/j!\), \(j\ge1\), for essential
suprema. For \(j\ge2\) the recurrence bounds this supremum by
\(1/j\) times the larger of itself and its predecessor.

To pass from \(\ind_{(0,\eta_0)}dv/v\) to the intensity of \(X\),
a finite equal mass is removed from below \(\eta_0\) and added
above it. This is exactly the defining equation for \(\eta_0\).
Couple the common process and use the same Poisson count for the
moved jumps. Then \(X\) dominates \(\eta_0 X_D\), with
\(X_D\) of density \(e^{-\gamma_E}\rho\), the classical
scale-invariant Poisson sum \cite{DickmanPPP}. For \(r=b/\eta_0\),
\[
 \delta\ge \frac{1}{(e-1)r}\int_r^\infty\rho(t)\,dt,\qquad
 \int_0^b tK(t)\,dt+b\delta=\int_0^b S(t)\,dt\le M.
\]
The first inequality follows by integrating \(H\) beyond \(b\).
The tail integral has negative logarithm asymptotic to \(r\log r\)
by the Dickman estimate and its unit-step recurrence. As
\(\delta\ll b e^{-T}\), this proves the upper bound. For the
truncated Dickman kernel above, \(S(t)=\rho(t/\eta)\) through \(b\)
and the admissible \(\eta\) is \((1-o(1))b\log V/V\). Using
\(\int_0^\infty\rho=e^{\gamma_E}\) gives the matching lower bound.

\section{An explicit cap without the contraction passes}
Let $\tau$ be the first time all circles longer than $s$ are
occupied and have all gaps at most $s$. On $E_m$ we have $\tau=m+1$.
At time $n$ an unsuccessful long circle is empty or has a named point
followed by an empty arc of length $s$. At most $1/s$ long circles and
$n$ starting points need be considered. For $\rho=1-s$ this gives
$\Pr(\tau>n)\le s^{-1}\rho^n+n\rho^{n-1}$, and hence
\[
 \E\tau\le T=n_0+n_0\rho^{n_0-1}/s+2\rho^{n_0}/s^2
 \qquad(n_0\ge1).
\]
If the only possible marked cycle has size $y>1/2$, its expected
marks are at most $y\E\tau$ by Wald's identity applied to the number
of points in that circle. They are also at most $y/(y-1/2)$ since
each marked gap is at least $y-1/2$. The minimum is always at most
$1+T/2$. For fixed $h$, finite truncation and smoothing can make
the prime deficit arbitrarily small at this fixed mark bound. The
strict composite reserve of the model in \cite[Sections 2--3]{model}
allows a convex mixture with a slightly enlarged copy of that model,
chosen to restore exact prime value at arbitrarily small cost to the cap.
Indeed for its shape $G_0$ there is some $\epsilon>0$ with
$(1+\epsilon)G_0\le1$ on all composites, by the product upper there
and the strict correction bound on its support. If the deficit is $e$,
use enlarged-component proportion $e/(e+\epsilon)$.
In this uncontracted construction only one atom can exceed $s$.
The sum of any two distinct atoms is strictly below $h$ provided
$3s<h$. This suffices for the signed conditional proof. A marked
cycle leaves either no label, contradicting that its marking atom
has mass less than $h$, or a singleton $j$, contradicting
$a_i+a_j<h$ for its marking atom $i$ and the distinct label $j$,
or at least two labels with zero cycle-sign mean.
Every cap strictly above $2+T/2$ follows, with a positive factor
floor depending on $h$ and the cap. Take $s=999h/3000$ and use
the following rational evaluations, rounded upwards.
\[
\begin{array}{c|rrrr}
 \alpha&3/8&19/50&23/50&49/100\\
 n_0&118&124&471&2366\\
 2+T/2\ \text{(upper)}&74.622&78.276&280.074&1351.925\\
 C&75&79&281&1352
\end{array}
\]
The circular spacing law and random covering estimates themselves are
classical \cite{rao,janson}. Spacing couplings for Ewens permutations and integer factorizations are developed in \cite{ABT}. The stopping multiplier \eqref{last-split} is used here
for its uniform physical upper across all cycle groupings.

\subsection*{Density of sets of composites}
In the flat problem the supremal density of a set of composites passing
the same tests relative to its density equals $1/C_*(h)$. For one
direction normalize the indicator. For the other take independent
uniforms $U_n$ and the set $A=\{n>1:U_n<a_n/C\}$ at any feasible cap
$C$. Hoeffding's inequality and a union bound over intervals, residues
and moduli bound every random row error by
$O(\sqrt{(x/q+1)\log x})$ almost surely at all large dyadic endpoints,
also for the M\"obius-weighted rows. Summing costs $x^{3/4+o(1)}$.
The set has density $1/C$. For the constructed model the comparison
set $\{n>1:U_n<1/C\}$ agrees term by term with $A$ off the rough
support and has relative density $1/C$ on the primes.

\section{Continuum certificates at fixed height}\label{certs}
In this section \(f\) denotes the deviation from the baseline, before
normalization at the prime. It takes the opposite sign to the removal
shape \(F\) in Section~\ref{cycles}. Partition \((\eta,\alpha')\) into small bins and
\((\alpha',1/2)\) into rough bins. The tables with \(2\eta=\alpha'\) use a single small bin. The
multi-bin tables record all the internal cuts; for example at
\(33/200\) the small lower endpoints are \(7/200,13/200,1/10,13/100\). Write
\(r\) for the vector of all bin counts. Give free value \(c_r\)
to a shape of total one with no giant and all parts in bins; an
omitted coefficient is zero. In each nonzero box the two smallest
small-bin lower endpoints, counted with multiplicity when there
are at least two, sum to at least \(\alpha'\). Thus a physical
pair of small parts with sum below \(\alpha'\) has zero free
coefficient. When there is exactly one small part \(s\) and \(j\)
rough parts add \(w_j H(s)\), where \(w_2=1,\ w_3=-1\) and all
other \(w_j=0\). A part below \(\eta\) always gives zero
deviation. Away from the finitely many bin walls
there are two kinds of physical lists, these free lists and lists with
a unique giant \(y>1/2\). We first extend the free data to the latter,
then determine \(H\) and one scalar coefficient by two signed equations.

\subsection{Inverting the ordinary row}
Write \(\|v\|=\sum_i v_i\) for a count vector, \(e_i\) for the unit of bin \(i\),
and \(\chi=\ind_{(1/2,\infty)}\). With convolution in the mass variable,
put
\[
 K_v=\mathop{*}_{i=0}^d
 \frac{(\ind_{I_i}(t)\,dt/t)^{*v_i}}{v_i!},\qquad K_0=\delta_0 .
\]
We use the same symbols for the densities of the nonempty measures.
For \(y>1/2\) define
\begin{align}
 L_d(y)&=\sum_{v\le d}(-1)^{\|v\|}
       [K_v*(\chi K_{d-v})](y),\label{Lkernel}\\
 T_d(y)&=(-1)^{\|d\|}K_d(y)+\sum_{v\le d}(-2)^{\|v\|}
       [K_v*(\chi K_{d-v})](y).\label{Tkernel}
\end{align}
Here \(d\) as a subscript is a count vector. For the constant-box
data the value with a giant \(y\) and remaining observed bin counts
\(z\) is \(-y\sum_{r\ge z}c_r L_{r-z}(y)\). In fact imposing the
ordinary row first gives the completion with no giant;
completing a larger observed list around a giant convolves with \(K_v\).
The vector-indexed convolution kernel \((K_v)_v\) has inverse
\(((-1)^{\|v\|}K_v)_v\), by the binomial theorem in each coordinate.
The truncation to giant masses can be placed at the innermost
completion: if the last mass exceeds half, all previous masses do too.
This proves \eqref{Lkernel}. The signed row adds the sign of each
remaining part. Expanding the giant value and combining both selections
of unobserved parts gives \(\sum_{v'\le v}\prod_i\binom{v_i}{v'_i}
=2^{\|v\|}\), giving \eqref{Tkernel}. These formulas include the
empty observation and a one-part completion with mass \(1/y\).

For a single pooled rough interval \((\alpha',1/2)\), denote the
corresponding kernels by \(R_j,L^R_j,T^R_j\).
Fragmenting a giant leaves every observed small pair in the free list. Hence, at every signed level strictly below \(\alpha'\) the only nonempty
observation with a nonzero deviation is one small part \(s\).
For \(s\) in small bin \(i\) its equation is
\begin{equation}\label{diagonal}
 H(s)=-\frac{\sum_{r\ge e_i}c_r T_{r-e_i}(1-s)}
                 {\sum_{j=2,3}w_j T^R_j(1-s)}.
\end{equation}
Pinning \(s\) removes one factorial occurrence in its bin. The
denominator stays positive on the entire small interval in each
certificate. For the contribution with the tag unobserved put
\(J_0(t)=\ind_{(\eta,\alpha')}(t)H(t)/t\), \(J_k=J_0*R_k\). Define
\begin{align*}
 P_k&=J_k+\sum_{v=1}^{k-1}(-1)^vR_v*(\chi J_{k-v})
              -\sum_{v=0}^{k-2}(-1)^vJ_v*(\chi R_{k-v}),\\
 S_k&=(-1)^{k+1}J_k+J_k+
     \sum_{v=1}^{k-1}(-2)^vR_v*(\chi J_{k-v})
             -2\sum_{v=0}^{k-2}(-2)^vJ_v*(\chi R_{k-v}).
\end{align*}
Here \(P_0=0\) on \(y>1/2\). In a giant row with \(b\) observed rough
parts and no observed small part the added value is
\(-y\sum_{j\ge b}w_jP_{j-b}(y)\). With one observed small part \(s\)
it is \(-yH(s)\sum_{j\ge b}w_jL^R_{j-b}(y)\); with more there is
no tagged contribution. These expressions follow by putting the tag
in each of the two factors of \eqref{Lkernel}. The corresponding
empty signed contribution is \(\sum_j w_j S_j(1)\) by
\eqref{Tkernel}. Let \(d_r\) be a fixed real direction supported on no-small boxes.
Vary \(c_r\) by \(t d_r\), where
\[
 t=-\frac{\sum_r c_rT_r(1)+\sum_j w_jS_j(1)}
              {\sum_r d_r T_r(1)} .
\]
The one-box certificates use a single \(d_g=1\). Some multi-bin
certificates use \(d_r=\operatorname{sgn}T_r(1)\) on no-small
boxes whose outward interval excludes zero. Every certificate
separates its denominator from zero. This preserves
\eqref{diagonal} and enforces the empty signed equation. In the
multi-box verification the common scalar is retained while summing
the responses to a giant or a prime.

\subsection{Enclosing all physical values}
The source supplement contains the rational tables and a verifier
for the whole continuous simplex. The following upper bounds are
rounded outwards. Here \(m\) is the number of mesh cells in \([0,1]\),
\(d_{\min}\) is a lower bound for the denominator in \eqref{diagonal},
\(p_+\) bounds \(f((1))\) above, and \([f_-,f_+]\) encloses all
nonprime values, including free boxes with coefficient zero.
\[
\begin{array}{rrrrrrr}
\toprule
\alpha'&m&\#c_r& d_{\min}&p_+&f_-&f_+\\
\midrule
11/100&480000&161&4.05824&-.980750&-.954415&.942909\\
13/100&800000&378&3.41527&-.990241&-.988389&.980170\\
29/200&240000&31 &3.45902&-.988205&-.948991&2.396238\\
3/20  &800000&110&3.35837&-.994857&-.953429&2.425556\\
61/400&800000&192&3.30644&-.993899&-.982502&2.417558\\
31/200&800000&111&3.25344&-.994902&-.991497&2.973112\\
33/200&400000&202&2.77297&-.987055&-.942858&2.364087\\
7/40&800000&536&2.54047&-.991527&-.990276&2.362787\\
9/50&800000&450&2.43747&-.992919&-.981533&2.861397\\
29/160&800000&547&2.41152&-.992695&-.981301&2.931399\\
\bottomrule
\end{array}
\]
The verifier computes \(1+f_+/(-p_+)\) using its exact rational
endpoints. The strict lower reserve is \(f_- -p_+>0\).
The three independently fitted six-bin tables use dyadic coefficients
of denominator \(2^{24}\) and mesh \(320000\). The rough edges after
the signed cutoff are \(1/5,11/40,7/20,17/40,1/2\). In particular
the \(31/200\) fit has small bin \((31/400,31/200)\). Their
independent verifier returns positivity reserves exceeding
\(.01018,.00777,.00461\), respectively in the order
\(3/20,61/400,31/200\). The supplement supplies these coefficients,
the independent implementation and the exact rational outputs.

The printed table rounds a second time and is intended to show the
size of the reserves. A check at one fixed cap takes the following steps.

Represent each cell of each signed kernel by upper and lower integers
in units of \(10^{-8}\). For \(t\in[i/m,(i+1)/m]\) enclose \(1/t\)
by outward rounding on its active bin. Convolution of two step
functions is linear between mesh vertices. Its value at \(k/m\)
is \(1/m\) times coefficient \(k-1\) of the product of their arrays.
On each new cell take the minimum of the lower endpoints and the
maximum of the upper endpoints. For signed kernels separate positive
and negative parts with their appropriate rounding. Exact finite
field transforms and Chinese remaindering give the integer products.
The code checks the product of the active moduli against a deterministic
bound on every coefficient. All bins and the cut at \(1/2\) meet
mesh boundaries. These steps successively enclose the kernels in
\eqref{Lkernel}--\eqref{diagonal} and their tagged convolutions.

For a giant cell, intersect the possible small-coordinate interval
with the complement of that giant cell and the sum of the other
observed bin intervals. A range-minimum and range-maximum query
includes every intersecting small-coordinate cell. The final product
uses both endpoints of the giant cell. One-sided traces on the bin
walls suffice for the integral equations. At a rational bin endpoint
a proper prime coordinate could agree with it only if \(n\) were a
prime power. The uniform bounds include all open cells and their
limiting values.

The lifting theorem in \cite{ladder} is stated for class data. Its mask estimate and the four transfer steps use bounded densities on fixed polyhedral bins, with piecewise Lipschitz dependence along the remaining coordinates. Here the minimum observed count parameter is one. To obtain an ordinary level margin, multiply the free data by the
proper half-subsum mask from \cite[Section 4]{ladder} and repeat both
signed solves with the masked columns. For signed observations of
total at most \(\alpha'\), a mixed subsum near half uses some and
omits some of the integrated variables. Holding their pairwise total
fixed, one included coordinate varies across an interval of length
\(O(\varepsilon)\). The fixed floor bounds the simplex densities
and the number of such choices. A subsum involving only observed
coordinates, or their complement, cannot be near half. In the
ordinary extension each fragmentation retains existing subsums.
Consequently the masked value vanishes on its forbidden half-strip
and changes by \(O(\varepsilon)\) elsewhere, by the same masking lemma.
The denominator and empty direction stay separated from zero,
and both corrections move by \(O(\varepsilon)\). The nonprime and
cap reserves therefore survive the normalization
\(a=1+f/|f((1))|\), including on the strip. The functions are
piecewise Lipschitz on fixed polytopes: the simple kernels are smooth
inside bins, convolution integrates over finitely many moving linear
faces, and division uses the uniform separation in \eqref{diagonal}.
The arithmetic lifting theorem of \cite{model} is stated for smooth
shapes. Its proof uses smoothness only to control variation in a prime
variable, to evaluate rows at the observed list of a fixed divisor,
and to approximate the test on logarithmic cells. Every wall here
has the form \(\sum_{i\in U}u_i=c\) with \(0<c<1\), and the row
identities hold off the walls. In absolute logarithms the coefficient
of each coordinate is either \(-c\) or \(1-c\). Keeping the other
prime variables fixed, a varying prime crosses each wall at most once.
The observed list of a fixed divisor meets each observed-coordinate
wall at most at one scale, a null set in the outer integral.
In the cell argument the cells of width \((\log X)^{-H}\) meeting a
wall fit into an interval of length \(O((\log X)^{-H})\) in one
residual normalized logarithm when the others are fixed. Apply the
cell-wise progression estimate to bound these cells. Their principal
terms cost \(O((\log X)^{1-H})\) times the trivial dyadic bound.
These observations give \eqref{flat} and the reflected estimates
with the asserted floor by the same lifting proof. This completes
the certificate part of Theorem~\ref{tables}.

\subsection{When two small parts must contribute}
There is a limitation on the support restriction used in the multi-bin
tables. Write \(f=A-1\) on a free list \(u=(u_1,\ldots,u_k)\) with
\(\max u_i<1/2\). The empty ordinary inverse and the empty signed row give
\(f((1))=\int Q(u)f(u)\,d\nu\), where \(Q=-\ell+t/3\) and
\[
 \ell=\sum_{|u_S|>1/2}(-1)^{k-\#S},\qquad
 t=(-1)^k+\sum_{|u_S|>1/2}(-2)^{k-\#S}.
\]
Here \(|u_S|\) is the mass of the indexed sublist. These are the
unbinned kernels of \eqref{Lkernel} and \eqref{Tkernel}, including
the full subset. Suppose the free perturbation is supported on
\(B_k=\{u:\min_{i<j}(u_i+u_j)\ge a,\ \max u_i<1/2\}\),
where \(1/3\le a<1/2\). Apart from null sets the possible counts
are three, four and five. In count three all pairs exceed half.
In count four exactly one pair in each complementary pair of pairs
exceeds half. In count five every triple exceeds half, since its
three pair-sums are at least \(a\). This gives \(Q=0,2,4\),
respectively. Thus the deficit is at most
\(2\nu_4(B_4)+4\nu_5(B_5)\), using only \(f\ge-1\).

For the least coordinate \(x\), put \(b=\max(x,a-x)\) and
\(r=1-x-(k-1)b\). The other \(k-1\) coordinates have product
at least \(b^{k-2}(b+r)\) when \(r\ge0\). Dropping their upper
restrictions gives
\[
 \nu_k(B_k)\le \frac{1}{(k-1)!(k-2)!}
   \int_{\max(0,((k-1)a-1)/(k-2))}^{1/k}
   \frac{r_+^{k-2}}{x b^{k-2}(b+r)}\,dx ,
\]
with integrand taken as zero for \(r<0\). The supplement encloses
this integral by rational boxes on either side of \(a/2\).
At least \(0.355055\) of the prime survives at \(a=1/3\) and
\(0.686197\) at \(a=13/36\), at arbitrary height. A model
removing the prime at the latter level therefore needs a contribution
of magnitude at least \(0.686197\) from free profiles with an
observable pair.

\section{Finite grids and the Goldbach comparison}\label{comparison}
The uniform height in this problem has the same normalization as the
whole-shape permutation grids of \cite[Section 8]{ladder}. The exact
zeros at mesh orders \(36,72\), floor \(1/36\), twisted level \(13/36\)
and height four hold at discrete cycle sizes. Verification on the
continuous cells above is what permits the arithmetic conclusions in
Theorem~\ref{tables}. There is a simple obstruction to using a single
grid by polynomial interpolation.

\begin{lemma}\label{analytic}
Suppose symmetric \(G_j\) are real analytic on the open total-one
simplex in each dimension \(j\), and \(G_j=0\) for all sufficiently
large \(j\). If the ordinary residual rows vanish almost everywhere
at every observation of total below some positive level, including
the empty observation, all \(G_j\) vanish.
\end{lemma}
\begin{proof}
At the greatest nonzero index \(j\ge2\), observing \(j-1\)
entries leaves only the one-coordinate completion. The row equals
\(G_j(s_1,\ldots,s_{j-1},1-\sum s_i)/(1-\sum s_i)\).
It vanishes on an open subset by continuity, hence on the entire
connected open simplex by real analyticity. The empty row then gives
the result in dimension one.
\end{proof}
For example assign \(M\) independent sample points to boxes of
masses \(u_1,\ldots,u_j\); average the grid perturbation of the
occupancies, giving zero if any box is empty. The resulting functions
are polynomials, retain the pointwise cap and retain the prime
value. Lemma~\ref{analytic} shows that any such finite interpolation
of a prime-free grid has an ordinary residual error at every positive
level. A cutoff and an exact correction would have to control both
that error and the physical cap. The \(13/36\) grids alone leave
the arithmetic height-four question there open.

\subsection*{Positive lower bounds on the label lengths}
Another exact interpolation gives explicit physical costs. Give each
of the \(M\) labels mass \(a+\delta U_i\), with
\(\delta=1-Ma>0\), where \(U\) is uniform on the simplex, independent
of the permutation. Group the masses along its cycles. For even
\(M\), \(a>1/(M+2)\) ensures that observing physical mass at most
one half uses at most \(M/2\) labels, with an open margin.
Conditionally on any specified observed labelled cycles and all atom
lengths the residual permutation is uniform, so the discrete zero
rows hold after grouping and disintegration. At \(M=72\) this
also gives the signed budget \(26\) through \(13/36\).

Write \(g\) for the discrete deviation, with \(g\ge-1,\ g((M))=-1\).
The grouped deviation relative to \(\nu_{k,1}\) at \(k\)
masses \(x_i\) is
\[
 \widetilde g(x)=\frac{M!\prod_i x_i}{\delta^{M-1}}
       \sum_{\substack{l_i\ge1\\\sum l_i=M}}
          g(l)\prod_i\frac{(x_i-a l_i)_+^{l_i-1}}{l_i!}.
\]
This is the Dirichlet density of the group totals times the cycle
index of the uniform permutation, normalized at its full cycle.
For \(l_i=1\) use the positive-side indicator. At \(x_i=j_i/M\)
for a proper partition \(j\), the coefficient of \(g(j)\) is
\(W_j=\delta^{1-k} M!\prod_i (j_i/M)^{j_i}/j_i!\).
If \(s=\delta/a\le2\), any other contributing assignment moves one
label from a donor \(d\) to a recipient \(b\) with \(x_b>1/s\).
Its coefficient divided by \(W_j\) is
\[
 \frac{j_b}{j_b+1}
 \left(1-\frac1{s x_b}\right)^{j_b}
 \left(1+\frac1{s x_d}\right)^{j_d-2}\le 2^{-M/2}.
\]
The product decreases with \(1/s\). At \(1/s=1/2\) the two
powers are at most \(2^{-M}\) and \(2^{M/2}\), respectively,
using \(x_b\le1\) and \(x_d\le1/2\). Assignments reaching a face
with zero slack in the recipient vanish there. Thus a bound
\(\widetilde g\le C-1\) gives \(g(j)\le(C-1)/W_j+(k-1)2^{-M/2}\).

The two empty rows sum separately to zero on odd cycle counts.
The prime atom has mass \(1/M\). Multiplying the centre inequality
by the uniform permutation probability and summing over odd
composite partitions gives
\[
  1\le(C-1)\frac{M^{M+1}}{M!}
        \sum_{\substack{k\ge3\\k\ {\rm odd}}}\frac{\delta^{k-1}}{k!}
        [z^M]\left(\sum_{j\ge j_0}\frac{(j-1)!}{j^j}z^j\right)^k
          + M H_M\,2^{-M/2}.
\]
Here \(j_0\) is the grid floor in labels and \(H_M=\sum_{j\le M}1/j\)
is the expected cycle count. At \((M,j_0)=(72,2)\) the rational
coefficient calculation with \(\delta\le2/(M+2)\) gives
\(C>5.58181\). At \((60,2)\) it gives \(C>5.06957\).
This lower bound for the uniform Dirichlet interpolation uses only
the empty rows and \(g\ge-1\). It concerns every admissible witness
on the indicated grid. The grouped-length laws themselves are
classical; see \cite{ABT} for permutation-spacing couplings.

For the particular certified \(72\)-grid witness of
\cite[Section 8]{ladder}, there is a stronger obstruction covering
arbitrary allocations. Consider the ordered tuple
\(j=(2,2,2,2,2,2,2,58)\). Its grid deviation is below \(-.23889\).
The deviations on \((2^6,3,57),(2^6,4,56),(2^5,3,3,56)\) are
all nonpositive. The source supplement gives the four class
values with their certified radii.

Suppose each ordered tuple \(l\) distributes its full signed
cycle-index mass \(M g(l)/(k!\prod l_i)\) on
\(R_l=\{x_i\ge a l_i,\ \sum x_i=1\}\), with any probability
distribution, \(1/74\le a\le1/72\). Such a distribution may depend
on the entire permutation. If \(R_l\) meets \(R_j\), then
\(\sum_i(l_i-j_i)_+\le 1/a-M\le2\). The nonzero grid floor is two,
so all possible contributing types are the four just listed.
In units \(M/(k!\prod j_i)\) the physical baseline mass of \(R_j\)
is at most
\[
 \frac{(1-Ma)^{k-1}}{M a^k(k-1)!}
       \le \frac{74}{72}\frac{2^7}{7!}=\frac{74}{2835}.
\]
Indeed the residual simplex has volume
\((1-Ma)^{k-1}/(k-1)!\) and \(x_i\ge a j_i\).
The negative mass from type \(j\) alone is more than nine times
this upper bound. Consequently the resulting measure gives negative
mass to \(R_j\). This calculation includes possible singular
allocations and boundary intersections.

\subsection*{The genuine source}
For a genuine Goldbach row the source weight is \(\Lambda(N-n)\).
Huang and Li \cite{HL} study its M\"obius twist with the full
initial-interval centre divided by \(\varphi(q)\) in reduced source
classes. For this particular row ordinary distribution follows
from Bombieri--Vinogradov, with a logarithmic loss at the square
root. A separate conditional estimate \cite{window} treats the
signed level \(N^{1/2-h}\) by bounding the variation of an odd
complementary-divisor profile. On rough odd composite shapes the
classical upper sieve bounds the limiting mass by four times the
simplex mass. This is an integrated inequality on composite factor
boxes. The pointwise inequality \(a_{N,n}\le C b_n\) defining
\(C_*^{\rm ref}\) is a condition on every integer and includes the prime
stratum. In particular the conditional Goldbach estimate of \cite{window}
uses the arithmetic upper only on those composite boxes. With the
classical coefficient four, the signed hypothesis at \(h=2^{-16}\)
gives a limiting Goldbach proportion greater than \(1/31\).
The maximum-conditioned calculation gives a proportion greater
than \(1/589\) at \(h=2^{-15}\) with the same classical coefficient.
With the switched coefficient \(3.440568\) on these boxes, the
interval bound of \cite{window} gives a proportion greater than \(1/10205\)
at \(h=1/15900\). With the same coefficient, a spatially weighted estimate, conditioned on
the largest small factor, gives relative error below \(0.996501886\)
and a limiting proportion greater than \(1/286\) at \(h=1/11500\)
\cite{window}. Both calculations use the signed hypothesis for the
actual source. The switched coefficient uses an additional estimate
for the ordinary distribution of products in the complementary range:
Proposition~5.2 of \cite{Lichtman}, with the factorization of its
Proposition~6.1, used at the shift~\(N\).

At fixed cap the variation estimate is also an explicit obstruction
for the models here. If \(D(u)=D_u g(0)\) for one of the odd profiles of \cite{window}, the
prime and all even-count lists have \(D=0\). The flat baseline has \(\int D\,d\nu_1=-g'(0)=0\), by the
Laplace-transform evaluation of the model first mean in \cite{window}. Hence
its two signs have equal mass \(\mathcal V/2\), where
\(\mathcal V=\int|D|\,d\nu_1\). In \eqref{bridge} the limiting
shape of the model obeys \(0\le A\le C\), so the relative prime
deficit is at most \(C\mathcal V/2\). For example, for the radius-15 odd quadratic spline of the
maximum-conditioned estimate in \cite{window}, the unrounded bound at
\(h=2^{-15}\) gives \(\mathcal V<0.499151\).
Monotonicity in the signed level excludes a height-four prime-free
model at and above \(\alpha=1/2-2^{-15}\). It leaves a wide
interval between this obstruction and the constructions in
Theorem~\ref{tables}.

\end{document}